\documentclass[11pt,oneside]{article}
\usepackage[paperwidth=7.5in,paperheight=10in,left=.87in,right=.87in,top=.93in,bottom=.92in,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,graphicx,microtype,xcolor,fancyhdr}
\definecolor{ink}{RGB}{13,70,88}
\definecolor{link}{RGB}{7,83,105}
\usepackage[colorlinks=true,linkcolor=link,urlcolor=link,citecolor=link,pdfauthor={David Ganz},pdftitle={The Computational Power of Partial Derivatives: PSPACE Completeness, Integral Universality and Apolar Geometry},bookmarksnumbered=true]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}

\newtheorem{example}[theorem]{Example}
\theoremstyle{remark}
\newtheorem{remark}[theorem]{Remark}
\allowdisplaybreaks
\begin{document}

\thispagestyle{plain}
\begin{center}
{\color{ink}\LARGE\bfseries The Computational Power of\\[2pt]
Partial Derivatives\par}
\vspace{6pt}
{\large\bfseries PSPACE Completeness, Integral Universality\\
and Apolar Geometry\par}
\vspace{12pt}
{\large David Ganz\par}
\end{center}
\begin{abstract}
One sparse polynomial can record an entire polynomial-space output in both its middle and its total dimension of partial derivatives. A logspace construction places the output in consecutive low bits of both integers, over every field simultaneously. The forms are homogeneous, multilinear and absolutely irreducible, with all nonzero coefficients equal to one and all derivative matrices totally unimodular. Threshold testing is PSPACE-complete even for a gap of two. A second construction puts independent outputs at consecutive derivative orders and in the total dimension of the same form. A separate integral construction realizes the nonunit Smith factors of exponentially large, polynomial-space accessible symmetric integer matrices with even diagonal. In an explicit version, changing one letter of one monomial selects among lists of matrices. We transfer these results to multiplication in smoothable complete intersections, to generic Jordan type in fixed positive characteristic, and to dimensions of derivations and, in characteristic zero, automorphism groups of apolar algebras.
\end{abstract}

\section{Introduction}
A polynomial is handed to us as a list of monomials. All coefficients
are one. How much can we learn by asking for a single digit of the
dimension of its space of partial derivatives?

Take a fully quantified Boolean formula. In logarithmic workspace we
can write a polynomial $P$ so that the total dimension is divisible
by four when the formula is false and is two modulo four when it is
true. The same test works on the derivatives of precisely half the
degree, on the same polynomial. One may do the linear algebra over
the rationals, the reals, or the field of two elements. Even the
exceptional primes that sometimes complicate rank calculations are
absent. Every minor of every derivative matrix is zero, one or minus one.

The example extends to a whole string of answers. Write $h_j(P)$ for
the dimension of the span of the order-$j$ derivatives and
$H(P)=\sum_j h_j(P)$ for the total, counting $P$ at order zero.
If $w$ is any polynomial-space computable integer with a known
polynomial bound $q$ on its bit length, we construct $P$ of degree
$2M$ such that
\begin{equation}\label{eq:lede}
 \left\lfloor\frac{h_M(P)}2\right\rfloor\bmod 2^q
 =\left\lfloor\frac{H(P)}2\right\rfloor\bmod 2^q=w .
\end{equation}
Here and below remainders are least nonnegative residues.
The reduction prints the polynomial and can print the higher bits
of both numbers without knowing $w$. The construction works even
when the polynomial defining the space bound has very large degree,
provided that bound is fixed for the machine. Its running time as a
transducer is polynomial in the input length. The matrix on which it
induces a rank change can have exponentially many rows.

\subsection{From counting to a single threshold}

Garc\'ia-Marco, Koiran, Pecatte and Thomass\'e \cite{GKM}
established $\#\mathsf P$-hardness for the dimension problem on
sparse polynomials and asked about membership in $\#\mathsf P$.
Huang's public proof \cite{Huang} gives a polynomial-space upper
bound and a PSPACE-hardness argument using the difference between
two dimension evaluations. His machine encoding is the starting
point for our proofs. The distinction between two evaluations and
a threshold is important. Two integers $N,N+b$ reveal a bit $b$
by subtraction even if computing the common background $N$ is as
hard as computing $b$. In such a situation the pair gives no
immediate threshold for either integer.

Our first goal is to make that background computable. We enforce
termination from every formal configuration. This gives an exact
edge count even in parts of the derivative matrix that do not encode
a legal run from the start state. We then arrange for every
partially specified configuration missing a tape cell to have a
unit column. Both adjustments matter because the derivative space
counts all monomial partitions, including those a simulation would
never use. A two-edge path tests connectivity without introducing
a determinant of magnitude two. The rank decreases by one on each
successful test. Transposition doubles the decrease at the middle.

Corollary~\ref{cor:th-complexity} proves completeness for deciding
whether either dimension is at least a supplied binary threshold.
In the hard instances the only possibilities are the threshold
itself and the integer two below it. The polynomial is absolutely
irreducible over every field. In particular, if this dimension
function on sparse multilinear inputs belonged to $\#\mathsf P$,
the threshold test would place $\mathsf{PSPACE}$ in $\mathsf{PP}$.
Indeed a count on $2^b$ paths can be tested against $1\le t\le2^b$
by adding a second half with $2^b-t+1$ accepting paths and asking
for strict majority. The converse inclusion follows by counting
paths in polynomial space. Thus membership would imply
$\mathsf{PP}=\mathsf{PSPACE}$. We do not separate these classes.
Nor does a gap of two at an exponentially large threshold give a
constant-factor inapproximability result.

A separate question is whether a procedure can read the answer
without the threshold. Theorem~\ref{thm:packing} proves
\eqref{eq:lede} by correcting the two backgrounds on the polynomial
itself. Theorem~\ref{thm:band} does more. One can prescribe a
different polynomial-space word at every one of polynomially many
consecutive orders on one side of the middle, with the reflected
orders fixed by symmetry. The passage from a single order to an
interval is an integral change of basis between symmetric Laurent
polynomials and powers of $X+2+X^{-1}$. It is possible to undo this
change with coefficients of polynomial bit length. The resulting
claim concerns low digits and differences. Theorem~\ref{thm:independent} gives the total dimension its own
word as well, using two adjacent balancing orders. These results
leave the absolute Hilbert function subject to its usual constraints.

\subsection{When ranks in every characteristic are insufficient}

Consider the one by one matrices $(2)$ and $(4)$. Their ranks
agree over every field, while their cokernels over the integers
are different. We ask how much of this finer integral information
can occur in one derivative matrix. Suppose a symmetric integer
matrix $A$ has even diagonal, exponentially bounded size and
exponentially bounded absolute entries. Suppose further that a
polynomial-space algorithm on binary indices returns each entry,
with the same space bound for finding the dimension. We produce
a sparse polynomial whose middle derivative matrix has exactly the
same nonzero nonunit Smith factors as $A$
(Theorem~\ref{sm:main}). The number of unit pivots and the number
of zero factors are left free. All other derivative matrices are
totally unimodular.

There is a reason for separating these assertions from the first
construction. A totally unimodular matrix of rank $r$ has an
$r$-minor equal to a unit when $r>0$, so all its nonzero invariant
factors are units. The integral construction keeps part of the
forest but changes the way its ends are joined. The prescribed
torsion is exactly where total unimodularity can fail.
Theorem~\ref{sm:large} shows that even a cyclic summand of order
$p^N$ with exponentially large $N$ can occur from a short list.
The logarithm of that order can already exceed the length of the
description by an exponential factor.

For explicit matrices we ask a complementary question. How small
can the change in a polynomial be when one switches from one
prescription to another? In Theorem~\ref{thm:switch} the changing
part is a single monomial $z_t\prod_{x\in X}x$. All other terms
are common. A system of intersecting subsets of $X$ assigns the
cuts of that monomial to rows of the target matrices. The allowed
number of rows depends on the degree. This construction counts the
extra units exactly and allows simultaneous changes at several
orders. It is independent of the polynomial-space access assumption.

\subsection{What the algebra remembers}

Let $k$ be a field and $P$ a nonzero homogeneous multilinear form
of degree $D$. Write
\[
 A_P=k[t_1,\ldots,t_n]/\operatorname{Ann}(P),\qquad
 t_i\cdot P=\partial P/\partial x_i .
\]
The annihilator here is taken in the ring of differential operators
with constant coefficients. The degree-$j$ map sending an operator
to its value on $P$ induces a vector space isomorphism from
$(A_P)_j$ to the order-$j$ derivative space. Since $t_i^2$ kills
$P$, all calculations on these inputs can equally be made with
squarefree contractions. No factorial is inverted in small
characteristic. We have
\[
 \dim_k(A_P)_j=h_j(P),\qquad \dim_k A_P=H(P).
\]
The coefficient of the top contraction gives a perfect pairing
between complementary degrees. Indeed a nonzero derivative has a
monomial whose coefficient is detected by a further contraction,
and the same argument works in the opposite degree. Thus this is
a graded Artinian Gorenstein algebra. This elementary form of inverse
system duality is part of the classical framework of Macaulay
\cite{Macaulay,IK}.

There are two different algebras in the applications. First, by
using the complements of the monomials of $P$ we construct a
larger complete intersection. Its Hilbert series is known in
advance. Even so, a single block multiplicity of multiplication by
one linear form recovers $H(P)$. The starting degrees of the long
strings recover the individual $h_j(P)$. The integral version keeps
track of Smith factors of a multiplication map. Second, on apolar
algebras themselves a separate construction transfers the output
to the dimensions of derivations and of K\"ahler differentials.
In characteristic zero this includes the dimension of the algebraic
automorphism group. In positive characteristic a tangent dimension
can exceed the dimension of the group.

\begin{center}
\small
\begin{tabular}{@{}p{.27\linewidth}p{.42\linewidth}p{.22\linewidth}@{}}
\toprule
Measurement & Input and conclusion & Reference\\
\midrule
Threshold & One monomial list, gap two & Cor.~\ref{cor:th-complexity}\\
Low digits & Same answer in two dimensions & Thm.~\ref{thm:packing}\\
Central interval & Independent orders and total & Thms.~\ref{thm:band}, \ref{thm:independent}\\
Hilbert equality & One changed occurrence & Thm.~\ref{thm:flag}\\
Smith factors & Implicit integral matrix, up to units and zeros & Thm.~\ref{sm:main}\\
Several matrices & One letter selects a list & Thm.~\ref{thm:switch}\\
Multiplication & Integral complete intersection & Thm.~\ref{sm:ci}\\
Jordan type & Generic in fixed positive characteristic & Thm.~\ref{app:jcost}\\
Derivations & Sparse inverse system & Thm.~\ref{app:dmain}\\
\bottomrule
\end{tabular}
\end{center}

\subsection{What changes in a small example}

Consider $P=abc+def$ on six letters. Its order profile is
$(1,6,6,1)$, since the six first derivatives are distinct
quadratic monomials. Replace the occurrence of $d$ by $a$ in the
second term. The result $Q=a(bc+ef)$ has first derivatives
\[
 bc+ef,\quad ac,\quad ab,\quad af,\quad ae
\]
and one zero derivative if we keep the old alphabet. Its profile
is $(1,5,5,1)$. One shared letter has changed the dimension by two.
The matrix mechanism is that two previously separate columns now
meet at one row. On a large input one must determine how many such
identifications are independent.

Here is the corresponding calculation for a path. Work in a vector
space with basis indexed by vertices. For each oriented edge $u v$
take the column $e_u-e_v$. In the quotient by the old columns, two
vertices agree exactly when they belong to the same connected
component. To see this, sum edge columns along a path, and in the
opposite direction use the sum of coordinates on a component. For
a new vertex $*$, append $e_s-e_*$ and $e_*-e_t$. If $s,t$ were
already joined the gain is one. Otherwise the gain is two.
The same is true in characteristic two.

\begin{center}
\setlength{\unitlength}{1pt}
\begin{picture}(352,87)
\put(0,74){\makebox(164,10){\small Separate components}}
\put(187,74){\makebox(164,10){\small Connected endpoints}}
\multiput(8,0)(186,0){2}{
 \put(16,29){\circle*{4}}\put(130,29){\circle*{4}}
 \put(73,29){\circle*{4}}
 \put(8,15){\makebox(16,10){$s$}}\put(122,15){\makebox(16,10){$t$}}
 \put(65,15){\makebox(16,10){$*$}}
 {\color{ink}\linethickness{1.1pt}\put(16,29){\line(1,0){114}}}
 \put(16,29){\line(1,2){14}}\put(130,29){\line(-1,2){14}}
 \put(30,57){\circle*{3}}\put(116,57){\circle*{3}}}
\put(224,57){\line(1,0){86}}
\put(0,0){\makebox(164,10){\small Two new directions}}
\put(187,0){\makebox(164,10){\small One new direction}}
\end{picture}
\end{center}
The upper segments stand for old paths, the horizontal edges at
the bottom for the two new columns. This is the decision made by
one block of the construction. A single occurrence of a monomial
gives many such columns because it can be differentiated in many
ways. The work in Section~\ref{sec:th-count} is to count all the
other ways, including those that encode no run whatsoever.

\subsection{Input conventions and relation to previous work}

The input size counts variable names, supports and every displayed
coefficient. A squarefree monomial is specified by a list of
distinct indices. We assume that supports in one list are distinct.
Renaming active variables consecutively does not affect the ranks.
Even if an ambient dimension is written in binary, only polynomially
many letters appear. In the complete intersection results every
square equation is explicitly present. Throughout, a fixed field
means that its characteristic is fixed. Ranks of the integer
matrices in this paper are computed in the corresponding prime
field. No effective presentation of arbitrary elements of an
uncountable field is needed.

A logspace transducer has a read-only input, a write-only output
and logarithmic work space. A metric reduction of functions has
the form $f(x)=b(x,g(a(x)))$ with the indicated resource bounds on
$a,b$. All function completeness statements concern deterministic
polynomial-space functions with polynomial output length. This
last bound is part of the statement, since writing a basis of a
derivative space can already take exponential length. A reduction
to a promise problem always produces inputs satisfying the promise,
and membership algorithms need only be correct on those inputs.
For the usual complexity conventions and quantified Boolean
formulas see \cite{AB}. Succinct graph representations provide a
useful general comparison \cite{GW}. In the present problem the
large graph must occur within the partitions of an explicitly
printed list, with strong correlations among its entries.

Derivative spaces are classical tools for proving arithmetic
circuit lower bounds \cite{NW}. Explicit polynomials with maximal
spaces of derivatives are studied, for example, by Gesmundo and
Landsberg \cite{GL}. Here it is the complexity of \emph{computing
the measure} which is at issue. The hard instances themselves
are easy to evaluate from their lists. In particular a lower bound
for determining a dimension from a list is logically different
from a circuit lower bound for the listed polynomial.

For the integral part the relevant background is Smith equivalence
\cite{StanleySmith} and the realization of prescribed torsion in
combinatorial structures \cite{NewmanTorsion}. For multiplication
maps, explicit Smith calculations in monomial complete intersections
\cite{CGJL}, the Lefschetz theory of such rings \cite{Stanley},
and mixed Hessian descriptions of graded ranks \cite{GZ} provide
related perspectives. We use the free extension description
\cite{IMMFree} and distinguish ordinary Jordan type from the graded
data surveyed in \cite{AIMSurvey}. The derivation calculation uses
a conormal map, a tensor product and a connected sum. Its relation
to the computation for a fixed tail in \cite{TailTest} is explained
where the rank identity is proved.

There are two paths through the proofs. For computational hardness,
follow the rank counts through calibration and then the last two
sections. For integral realization, begin with
Section~\ref{sec:sm} and continue through the complete intersection
and the explicit selection theorem. The arguments give the
constructions without relying on external proof files.

\begingroup
\small\tableofcontents
\endgroup

\section{A threshold with a computable background}\label{sec:th-background}

In this part a form is an explicit sum of distinct squarefree monomials.
The order-$j$ derivative matrix has rows indexed by $j$-subsets of
the variables and columns indexed by $(D-j)$-subsets, where $D$ is
the degree. The entry is one when the two subsets are disjoint and
their union is a term, and zero otherwise. In particular this is
an integer matrix before one specifies a field. Over any field its
rank $h_j$ is the dimension at order $j$, since differentiations with a
repetition give zero and the column monomials are independent. We use
\[
 H=\sum_{j=0}^D h_j.
\]
This includes the form itself. The sum computes the dimension of the
space spanned by all derivatives because the orders have distinct
residual degrees. We may retain all-zero rows and columns throughout.

The question about exact computation of $H$ goes back to
Garc\'ia-Marco, Koiran, Pecatte and Thomass\'e \cite{GKM}. There is
an important distinction between using two dimension evaluations
and asking for a threshold on one form. Huang \cite[\S3]{Huang}
represents a machine by state variables, transition variables and pairs
of tape literals. In a matrix of derivatives one can then see a graph
whose vertices include machine configurations. Huang computes the
\emph{difference} of two dimension evaluations over the rationals,
using a reversible machine and a triangle. We use this encoding and
its decomposition by the two types of labels. We give the proof in
full because we change the machine, the closure test and the
treatment of configurations missing some tape cells. The rank of
the matrix before the closure test will itself be computable.

\begin{theorem}[Exact output with known offsets]\label{thm:th-exact}
Let $w(x)$ be computable in deterministic polynomial space with
$0\le w(x)<2^q$, where $q=q(|x|)\ge 1$ is polynomially bounded and
logspace constructible. A deterministic logspace transducer prints a
sparse homogeneous multilinear form $P$ with all listed coefficients
one, together with even offsets $K,K'$ in binary. The degree $D=2M$
is polynomially bounded and can be chosen at least $2q+4$. Over
every field simultaneously,
\[
 h_M(P)=K+2w(x),\qquad H(P)=K'+2w(x).
\]
The form is absolutely irreducible. Every order matrix is totally
unimodular, meaning that all its square minors over the integers
belong to $\{0,1,-1\}$. The dimensions at all orders other than $M$
can also be printed in deterministic logspace from the reduction input.
One can prescribe $M$ to be any logspace constructible polynomially
bounded integer above the construction's polynomial minimum.
\end{theorem}

Here and below the transducer for a fixed function may depend on
its algorithm and the chosen space and length bounds. It never needs
a table of configurations. In particular the procedure printing
the offsets has no access to the value of $w$.

\subsection{Where a rank difference can lose information}

For a finite graph with one signed incidence column per edge,
the rank is the number of vertices minus the number of connected
components, with isolated vertices included. To see this, a linear
functional on the vertex space vanishes on all columns precisely when
it is constant on each component. A path of length two between old
vertices, with a new internal vertex, increases rank by one if the old
vertices are connected and by two otherwise. This holds also over
fields of characteristic two.

For instance start with vertices $s,u,t$ and edges $su,ut$.
Writing $e_v$ for the coordinate of vertex $v$, the new columns
$e_s-e_*$ and $e_t-e_*$ have difference in the old span.
Either column gives one new direction. Remove the edge $ut$
before inserting the path and the difference is no longer in the
span. Now one gains both directions. These two comparisons have
different starting ranks. In fact both final ranks are three.
This illustrates the risk of reading a threshold directly from a
change of rank. One needs to control what the old columns contribute,
even those unrelated to the designated computation.

There are three issues in obtaining this control.
\begin{enumerate}
\item The derivative matrix represents the entire configuration
graph. A guarantee about the computation from the blank tape
does not count the components containing arbitrary garbage.
We arrange that the entire graph is a forest. Counting edges then
suffices.
\item Some rows encode only a partial assignment. There can be many
such rows even at the middle order. We add monomials giving a unit
column for every missed cell and count the resulting extra rows.
\item A single decision gives one independent rank change in the
incidence block. To weight it by $2^a$ we use $a$ free reserve
bits. A row meeting all cells can contain \emph{both} literals at a
cell. The reserve bits therefore require an inspection stage even
though the computation ignores their values.
\end{enumerate}
We first formalize the machine properties needed for all three steps.

\subsection{A finite rule system with a forest on every assignment}

There are $m$ binary tape cells and a finite set $V$ of controls.
A rule at cell $i$ has the form
\[
 \rho:(v,b)\longrightarrow(v',b').
\]
It is enabled in control $v$ when cell $i$ contains $b$, changes
the control to $v'$ and writes $b'$ there. Other cells are untouched.
The cell is part of the rule. At a control with outgoing rules we
use one read location and at most one rule per possible bit there.
The vertices of the configuration graph are \emph{all}
$(v,\sigma)\in V\times\{0,1\}^m$. The edges are the enabled
rule applications. Denote the list of rules by $E$.

\begin{lemma}[Forest on all assignments]\label{lem:th-forest}
Fix $x$ and $0\le a<q$. Write $w_a$ for bit $a$ of $w(x)$, starting
at the least significant bit, and $\chi=1-w_a$. There is a rule
system of polynomial size with the following properties.
\begin{enumerate}
\item The controls have two phases and every rule changes phase.
Distinct designated controls $s,t$ have phase zero. No rule leaves $t$.
The configuration graph is a forest after forgetting orientations.
Every tree has a unique sink towards which all its edges point.
\item There are $a$ reserve cells. Rules on them preserve their
values. From $s$ there is a preliminary inspection of every reserve
cell in order. Each must be read to get past this stage. After this
stage no reserve cell is read.
\item For each reserve word $b$, let $\sigma_b$ be zero off the
reserve cells and equal to $b$ on them. The vertices
$(s,\sigma_b)$ and $(t,\sigma_b)$ lie in one component precisely
when $\chi=1$.
\item The list can be generated in deterministic logspace on $x,a$.
One polynomially bounded $m\ge q+1$ suffices for all $a$ and may be
increased by padding.
\end{enumerate}
\end{lemma}

\begin{proof}
Fix a deterministic space-bounded decider for the complemented bit.
It exists by running the output algorithm, keeping track of its
output length and selecting the indicated bit, with zero extension
to length $q$. Use a common polynomial space bound for all bit
indices, enlarged to hold input and index. We describe explicitly
how to pass from the ordinary space bound to a statement about every
control on every tape.

\paragraph{Simulation.}
The work region consists of a polynomially bounded number of
fixed-length binary blocks. The positions of the finitely many heads
and the finite state are recorded in the control. A machine with
a fixed number of tapes admits polynomially many such tuples of
positions. One simulated step reads the blocks at the current heads
into the finite control in a prescribed sequence, consults the
transition table, writes the resulting bits one at a time and changes
the indicated positions. A bit which must be written without a prior
condition is handled by giving both alternatives for the old bit.
Invalid symbol codes or out-of-range moves may be made terminal.
Any transition of the control alone can use a read preserving a
nonreserve bit. Use distinct controls for the stages of reading and
writing. There are no backward jumps inside one simulation step.

\paragraph{Time bound and clock.}
Before introducing a clock the number of configurations at boundaries
of simulated steps is at most $B\,2^p$, where $p$ is the number of
work bits and $B$ is a known polynomial upper bound on boundary
controls. An intended halting computation cannot repeat a boundary
configuration, by determinism. Choose a clock of
$p+\lceil\log_2(B+1)\rceil+2$ bits. On a nonterminal step the new
boundary is entered only after incrementing the clock. One can scan
from low to high positions with a carry in the control, advancing
the position on either bit. At the end a remaining carry enters a
rejecting sink. The simulation uses no clock bit as work storage.

In particular every passage from one boundary to another
increases the clock strictly, even if the starting work bits were
arbitrary. A control in the middle of a carry scan on an arbitrary
tape might initially represent a wrong carry. It still reaches a
boundary or a terminal region after finitely many stages. A cycle
would have to pass through a boundary and would then require a
strictly increasing clock on a closed walk. This is impossible.

\paragraph{Entry and exit.}
Use $q$ extra positions to make room for the reserves and choose the
first $a$ of these for the present run. The rest can be unused
nonreserve positions. A sequence of fresh controls reads and
preserves the reserves in order. On either bit the sequence advances.
A following initialization sequence writes the hardwired input,
index and designated initial work contents and sets the clock to
zero. The only routes out of the simulation go to terminal controls
or to cleanup. On acceptance a sequence of writes resets every
nonreserve position, including the clock, to zero and ends at $t$.
There is no route back from cleanup. These entry and exit chains
introduce no cycles. For $a=0$ the inspection is empty. Extra
nonreserve positions can always be initialized and cleared in the
same way. On a designated start tape the simulation does not overflow
before the intended halt.

\paragraph{Phases and the undirected graph.}
Replace every rule by two using its own private intermediate control.
The first reads and writes as before and enters that control.
The second checks the newly written bit, preserves it and enters the
old target. Give original controls phase zero and private controls
phase one. An arbitrary assignment at a private control either stops
there or follows the second rule. A cycle after subdivision would
contract to a cycle before subdivision. Thus the graph is still acyclic
as a directed graph, and outdegree is at most one.

Every vertex has a unique eventual sink since the graph is finite.
These sinks agree across each edge and hence on each undirected
component. In a component of $b'$ vertices exactly $b'-1$ vertices
have an outgoing edge. Consequently its connected underlying
multigraph has $b'-1$ edges and is a tree. This argument also
excludes repeated undirected edges. In particular the designated
terminal, already a sink, is connected to the start exactly when
the start reaches it. The tape cleanup and the preservation of
the reserve word identify this event with $\chi=1$.

\paragraph{Uniformity.}
All counts used to allocate positions and controls may be fixed
polynomial upper bounds with an explicit clock width as above.
The positions, stage indices and bit index need logarithmic space.
A transducer enumerates the controls and rules by nested counters,
using the fixed local transition table and rescanning the input to
recover individual initialization bits. Private intermediate
controls can be indexed by the original rule. This constructs the
description without running any simulated step on an unknown
configuration.
\end{proof}

\begin{remark}
The phase condition is used to sign matrix rows. The forest property
is used for a different purpose, namely the computation of absolute
rank before any closing columns are added. Even a bipartite graph
may have cycles preventing the identification of rank with edge
count. The clock addresses this second issue.
\end{remark}

\section{Counting all four blocks of the derivative matrix}
\label{sec:th-count}

We use the same labels on all derivative orders of a single form.
Throughout the section set
\[
  D=2m+2,\qquad M=m+1,\qquad v=|V|,\qquad e=|E|.
\]
Write $e_0$ for the number of bit-preserving rules and $e_1=e-e_0$
for the number of bit-flipping rules, both \emph{after} subdivision.
In counting formulas let $c(n,r)=\binom nr$ with value zero if
$r<0$ or $r>n$. Put
\begin{align*}
 U(n,r)&=[X^r](2X+X^2)^n,\\
 Y(r)&=e_0c(2m-1,r)+e_1\big(2c(2m-1,r)-c(2m-2,r)\big).
\end{align*}
We interpret coefficients with negative indices as zero. The
polynomial for $U$ gives two choices for a single literal in a cell
and one for a doubled cell. Thus $U$ counts subsets meeting all
$n$ cells. In contrast $Y$ will count subsets with no obligation
to meet any particular cell.

\subsection{Terms and labels}

Write $\ell_{i,0},\ell_{i,1}$ for the literal variables at cell $i$,
and let $L$ consist of all $2m$ literals. For a set $A$ of variables
write $x_A$ for their product. Define
\[
 R_i=\prod_{h\ne i}\ell_{h,0}\ell_{h,1}.
\]
The state labels are $Z_u$ for $u\in V$, together with private
labels $Z_0,Z_*$. The second kind of label, denoted by $W$ with
various subscripts, indexes groups of terms. Every monomial will
have precisely one label of each kind. All named variable classes
are disjoint. In particular a filler belonging to a single group
is distinct from every other filler.

First define $f$ by adding the following three types of terms.
\begin{enumerate}
\item For each rule $\rho$ reading cell $i$ and passing from
$(u,b)$ to $(u',b')$, put in
\[
 W_\rho y_\rho R_i
       (Z_u\ell_{i,b}+Z_{u'}\ell_{i,b'}).
\]
Here $y_\rho$ is private to this rule.
\item Put in the padding term $W_0 Z_0 x_L$. Its labels are used
nowhere else.
\item For each $u\in V$ and each cell $i$ put in a saturation term
\[
 Z_u W_{u,i} p_{u,i} q_{u,i} R_i .
\]
Both fillers $p_{u,i},q_{u,i}$ are private to this term.
\end{enumerate}
For the closing terms define a set $S$ with one zero literal at each
nonreserve position, both literals at every reserve position, and
$m-a$ fresh helper variables. Its size is $(m-a)+2a+(m-a)=2m$.
Introduce two more labels $W_A,W_B$ and define
\begin{equation}\label{eq:th-close}
 g_a=f+x_S\big(W_A(Z_s+Z_*)+W_B(Z_*+Z_t)\big).
\end{equation}
Give $Z_*$ phase one. The isolated label $Z_0$ may be given either
phase. All terms are squarefree and have degree $D$. The two endpoints
of each rule have different phases, so all state and group label
pairs appearing in this construction occur exactly once. In
particular there is no cancellation in any characteristic.

The number of terms in $g_a$ is $2e+1+vm+4$. A listing requires no
enumeration of the configurations. Every $R_i$ is a product of a
polynomial number of literal variables. Both the labels and the
individual variables in a term can be generated by looping over the
data of Lemma~\ref{lem:th-forest}.

\subsection{Incidence matrices and integral minors}

At order $j$ group a row according to the number of state and group
labels in its subset, in that order. Any row containing two labels
of one kind is zero. In a nonzero entry the column must have
complementary label counts. After permutations one gets the following
blocks. Each row of the table refers to an entire submatrix.
\[
\begin{array}{c|c|c}
 \text{row label counts} & \text{column label counts} & \text{rank}\\ \hline
 (0,0)&(1,1)&N_j\\
 (1,0)&(0,1)&B_j\\
 (0,1)&(1,0)&B_{D-j}\\
 (1,1)&(0,0)&N_{D-j}
\end{array}
\]
The last two equalities use transposition. We specify the form
as an argument when needed. Thus
\begin{equation}\label{eq:th-four}
 h_j=N_j+N_{D-j}+B_j+B_{D-j}.
\end{equation}

\begin{lemma}\label{lem:th-tu}
All order matrices of both $f$ and $g_a$ are totally unimodular.
\end{lemma}

\begin{proof}
A column of the first block has at most one entry because its two
labels determine the monomial and then the row is the complement.
Here and below we count only nonzero entries. In the second block
a group label fixes at most two terms. Whenever a column has two
entries their state phases differ. Negating the rows of one phase
therefore gives columns of size at most two with opposite signs on
every doubleton.

Take any square submatrix after signing. A zero column gives
determinant zero. If a column has a single entry, expand along it
and use induction on the size. Otherwise every column has sum zero
and the rows are dependent. This proves the minor bound for these
two blocks and their transposes. Finally a square submatrix of a
block direct sum has zero determinant if its row and column counts
within some block differ, by the determinant expansion. When they
agree the minor factors up to sign into minors of the blocks.
Undoing signs and permutations finishes the proof.
\end{proof}

In particular the following ranks can be counted over the integers
without having to exclude any primes. We will also see the ranks
directly over an arbitrary field.

\subsection{The block with both labels in the column}

The rank of the first block is exactly its number of supported rows.
Indeed for each such row a witnessing column is a unit vector. The
padding term supplies all $j$-subsets of $L$. A row using $y_\rho$
must use $j-1$ literals from one of the two supports left after the
labels and $y_\rho$ have been stripped off. A preserving rule
gives the same support of size $2m-1$ twice. A flipping rule gives
two such supports with intersection of size $2m-2$. Inclusion and
exclusion over those two families, followed by summation over rules,
gives $Y(j-1)$.

A row using a saturation filler must be a subset of the corresponding
stripped support of size $2m$. To use at least one filler it must
avoid being entirely in the $2m-2$ literals outside that cell.
Different saturation terms give disjoint families of such rows.
Consequently
\begin{equation}\label{eq:th-c}
 N_j(f)=c(2m,j)+Y(j-1)
      +vm\big(c(2m,j)-c(2m-2,j)\big).
\end{equation}
The closing terms all have the same stripped support $S$.
A subset of $S$ without a helper already occurs in the padding term.
The remaining rows are new. Hence
\begin{equation}\label{eq:th-cgain}
 N_j(g_a)-N_j(f)=c(2m,j)-c(m+a,j).
\end{equation}
These formulas include $j=0$, where the empty subset is counted
just once.

\subsection{The block with the state in the row before closure}

Set $k=j-1$. A row of this block consists of a state variable and
a $k$-subset of the variables other than the labels. We show that
\begin{equation}\label{eq:th-b}
\begin{aligned}
 B_j(f)={}&c(2m,k)+v\big(c(2m,k)-U(m,k)\big)\\
          &+e\,U(m-1,k-1)\\
          &+vm\big(c(2m,k)-c(2m-2,k)\big)+Y(2m-k).
\end{aligned}
\end{equation}
To justify the addition, we partition the rows so that no column
meets two parts. A padding or saturation column meets only one row.
A rule column has its own private variable $y_\rho$ either on the
column side or on every incident row. In the latter case the rows
are assigned to that rule. In the former case the incident rows
use only literals in addition to the state. We call these subsets
pure. A doubleton of pure rows agrees on all cells other than the
read cell. At that cell either both rows omit the cell or both use
exactly one literal there. Indeed, a residual subset containing a
read literal can occur at both ends only when the literal is the
same at both ends, and it then removes that literal from both rows.
This proves that a column on pure rows cannot cross from a missed
cell to full coverage. We can now compute five independent ranks.

\paragraph{Padding.}
The only terms involving $Z_0$ come from padding, so all
$c(2m,k)$ choices of its literals have unit columns.

\paragraph{A missed cell.}
Take a control $u$ and a pure subset $A$ missing cell $i$.
The complementary column in the saturation term at $(u,i)$ is
a unit vector in row $(Z_u,A)$. Every choice counted by
$c(2m,k)-U(m,k)$ therefore contributes rank one for each control,
irrespective of how many different missed cells certify it. The
saturation terms are important here. Without them a component
count for partial assignments might depend on the computation.

\paragraph{Full coverage.}
For pure subsets meeting all cells there are no saturation columns.
Fix the set $J$ of doubled cells, those represented by both
literals. The other cells are represented singly and give a bit
assignment there. A rule reading a doubled cell cannot meet such
a row, since its support contains only one literal at its read
cell. A rule reading a singly occupied cell can meet a row if the
state and bit match the corresponding endpoint of the rule.
The complementary column then contains $W_\rho,y_\rho$ and the
unselected literals outside the read cell. Its other endpoint is
present, since these complementary literals are shared by both
terms. Thus every incident column has two entries and stays within
the same doubled set. Signing gives the incidence matrix of the
following graph.

Assign bit zero at every doubled cell and delete all rules that read
any of these cells. The configurations with those bits fixed at zero
then carry precisely the induced rule applications under discussion.
This identifies the graph of columns with a subgraph of the forest
of Lemma~\ref{lem:th-forest}. In particular its signed columns are
independent, by successively removing a leaf and its incident edge.
An isolated row, which is possible here, contributes no rank.

It remains to count the edges, including across all $J$. A rule
at $i$ prescribes a single literal in its read cell at the source.
Every subset of size $k-1$ meeting all $m-1$ other cells gives
exactly one edge by that rule, since the target is fixed as well.
Distinct choices give distinct complementary columns. The count
is $e\,U(m-1,k-1)$.

\paragraph{Saturation fillers.}
A row using a saturation filler has a fixed state and a unit column.
For each of the $vm$ choices of a saturation term the number of
such rows is $c(2m,k)-c(2m-2,k)$.

\paragraph{A private rule variable.}
If the row contains $y_\rho$, the state determines which of the
two terms it came from. The row therefore has at most one entry.
Now the supported \emph{columns} are independent. In a column
with label $W_\rho$ the $2m-k$ other variables are literals in
one of the two stripped supports. The same count of a union used
in \eqref{eq:th-c} gives $Y(2m-k)$, with the complementary index.

This proves \eqref{eq:th-b}. For $j=0$ or $j=D$ the entire expression
vanishes under the stated conventions. The use of the complementary
index in the last term can also be checked at $k=2m$. Each private
rule then supplies just the single column indexed by $W_\rho$,
regardless of how many of its two terms are being used as rows.

\subsection{Exact rank gain of the path}

For the phase-signed state block, the two new labels $W_A,W_B$
give a two-edge path for each $k$-subset $A$ of $S$. Its rows have
that same subset and successive state labels $Z_s,Z_*,Z_t$.
The row with label $Z_*$ is new in each case. Define
\[
 T_a(k)=[X^k]X^{m-a}(2X+X^2)^a.
\]
This is the number of subsets of $S$ using no helpers, meeting all
cells and having size $k$. The nonreserve literals are forced and
the reserve choices account for the polynomial power. We claim
\begin{equation}\label{eq:th-bgain}
 B_j(g_a)-B_j(f)
 =2c(2m,k)-c(m+a,k)+T_a(k)
   -\mathbf{1}_{k=m}\,2^a\chi .
\end{equation}

There are three cases.
\begin{enumerate}
\item If $A$ contains a helper then all three rows are new. They
occur on this path only. The gain is two for each of the
$c(2m,k)-c(m+a,k)$ choices.
\item If $A$ contains no helper and misses a cell, both old endpoints
are individually in the column span by saturation. Modulo that span
the two new columns contribute just one dimension on the new
internal row. This gives $c(m+a,k)-T_a(k)$ in all.
\item If $A$ contains no helper and meets every cell, the old
columns give a forest. All nonreserve literals in $A$ represent
zero. Each reserve position either is doubled or represents a bit.
Different such patterns lie in disjoint old components. Indeed,
the doubled set is invariant along each edge, and at singly
occupied reserve positions the bit is invariant because the only
rules there preserve it. The different paths can thus be treated
independently.

Suppose a reserve position is doubled. In the restricted forest
the corresponding inspection rule is disabled. The directed run
from the start cannot get past that stage, so it does not reach the
terminal configuration. In this subgraph outdegree is still at most
one, and the designated terminal is still a sink. Equality of eventual
sinks on an undirected component shows that the endpoints are
disconnected. The gain is two. With no doubled reserve position,
one has $k=m$ and precisely the start and terminal assignments of
Lemma~\ref{lem:th-forest}. The gain is then $2-\chi$.
There are $2^a$ such assignments, including one when $a=0$.
\end{enumerate}
The three cases add to \eqref{eq:th-bgain}. In particular the correction
at $k=m$ is unaffected by any isolated old rows because the component
calculation includes isolated vertices.

For a small check, take $m=4$ and $a=2$. The polynomial counting
the third case is
\[
 X^2(2X+X^2)^2=4X^4+4X^5+X^6.
\]
Of its nine subsets, four encode genuine complete tapes and five
have a disabled inspection. The rank gain from this part at $k=4$
is $8-4\chi$. At $k=5$ it is eight, and at $k=6$ it is two.
This count illustrates why simply treating a doubled position as
another legal reserve value would give a wrong correction at more
than one order.

\subsection{The individual bit and uniform arithmetic}

\begin{proposition}\label{prop:th-bit}
For a rule system as in Lemma~\ref{lem:th-forest}, with designated
answer $\chi$, the form $g_a$ of \eqref{eq:th-close} has
\[
 h_M(g_a)=A_a-2^{a+1}\chi,\qquad H(g_a)=B_a-2^{a+1}\chi .
\]
Here $A_a,B_a$ are even integers. They and all nonmiddle dimensions
are computable in deterministic logspace from $m,a,v,e_0,e_1$
given as polynomially bounded counters in the reduction. Every
matrix is totally unimodular.
\end{proposition}

\begin{proof}
Use the right sides of \eqref{eq:th-c}, \eqref{eq:th-cgain},
\eqref{eq:th-b}, \eqref{eq:th-bgain}, omitting the last correction
in \eqref{eq:th-bgain}. Denote the two resulting block ranks by
$\widehat N_j,\widehat B_j$ and form the background numbers
\[
 b_j=\widehat N_j+\widehat N_{D-j}+\widehat B_j+\widehat B_{D-j}.
\]
The hats mean formal background values and do not require realizing
a rejecting machine with the same parameters. Define $A_a=b_M$ and
$B_a=\sum_{j=0}^D b_j$. By \eqref{eq:th-four}, only $b_M$ requires
a correction for the actual machine. The two appearances of the
state block at that order yield twice $-2^a\chi$. The offsets are
even since $b_M$ is twice a sum and the remaining indices pair under
$j\mapsto D-j$. Total unimodularity is Lemma~\ref{lem:th-tu}.

For the space bound, the coefficient formulas have the explicit
interpretations
\[
 U(n,r)=\binom n{r-n}2^{2n-r}\quad(n\le r\le 2n),
 \qquad
 T_a(k)=U(a,k-m+a).
\]
Use zero outside the indicated range in the first identity. All
numbers have polynomial bit length. The possibly large numerical
values make a distinction between polynomial time and logarithmic
workspace relevant here.

We use the uniform threshold circuit bounds for iterated multiplication
and division of Hesse, Allender and Barrington \cite{HAB}.
In particular a requested bit of a product of polynomially many
polynomial-bit integers, or of the quotient of two such integers
with nonzero divisor, is computable in deterministic logspace.
Indeed a uniform constant-depth threshold circuit can be evaluated
by recomputing predecessor values with a logarithmic-space counter
for each of constantly many active gates. Iterated addition is
available as well, or one can compute a requested bit by scanning
from low to high positions with a logarithmic-space carry for a
polynomial number of summands.

For a binomial coefficient generate the factorial factors by counters,
take the iterated products and divide exactly. A constant number of
nested computations of this kind suffices for each summand in $b_j$.
A bit requested from an intermediate number can be recomputed
without storing that number. The number of orders in $B_a$ is
polynomial. Sum positive and negative terms separately and subtract
by ordinary borrowing. All depths of subroutine composition here
are bounded independently of $q,m$. Thus a requested output bit
can be computed with logarithmic work space. A polynomial upper
bound on the bit length permits printing the numbers in either
order, omitting leading zeros by a preliminary scan if needed.
\end{proof}

\begin{remark}[Changing the answer while retaining the counts]
The proof uses determinism, acyclicity, the phases and the reserve
inspection, with no lower bound on the indegree of an intermediate
control. In particular one may implement a flag by having a
phase-zero control after inspection check and preserve a nonreserve
zero bit and pass to either of two phase-one controls according to the
hardwired flag. Put both phase-one controls in both descriptions,
with fixed continuations to phase-zero initializations. Each continuation
checks and preserves that same bit. The two initializations may write
the flag into distinct versions of the initial work contents before the
common simulation. Alternatively they may lead directly to rejection
or accepting cleanup, respecting the phases by subdivision. All
branches used here are forward stages of the construction. A malformed
tape failing a required check simply stops. The numbers of controls,
preserving rules and flipping rules stay fixed. In the two forms just
the target state label of the changed transition term differs.
This permits choosing the bit $\chi$ of an auxiliary constant decision
without changing $A_a$ or $B_a$.
\end{remark}

\subsection{Combining independent computations}

\begin{lemma}\label{lem:th-disjoint}
Let $P_1,\ldots,P_b$, $b\ge 2$, be nonzero homogeneous multilinear
forms of common degree $D>0$ on disjoint variable sets. For
$P=\sum_i P_i$ the profile satisfies
\[
 h_j(P)=\sum_i h_j(P_i)\quad(0<j<D),\qquad
 H(P)=\sum_i H(P_i)-2(b-1).
\]
If all the individual derivative matrices have integral entries and
are totally unimodular, so are those of $P$. The sum is absolutely
irreducible over any field over which all the indicated summands
remain nonzero.
\end{lemma}

\begin{proof}
At interior orders both row and column subsets are nonempty. A
nonzero entry thus determines the same summand from either side,
and the matrix is a direct sum up to zeros. At each endpoint the
rank is one. The endpoint matrix has only one row or only one
column, with entries inherited from the summands. This proves the
dimension and minor claims.

For irreducibility work over an algebraic closure. In a factorization
$P=AB$ into two nonconstant polynomials, additivity of the degree
in each variable implies disjoint variable sets for $A$ and $B$.
Both are homogeneous by additivity of the least and greatest total
degrees of terms under multiplication. Since the variable sets
are disjoint, every pair of terms, one from each factor, gives a
unique product term with nonzero coefficient. Choose terms of
$P$ in two different summands. Their factorizations into terms of
$A$ and $B$ can be recombined, taking the first term's $A$ part
and the second term's $B$ part. Each part has positive degree, so
this yields a mixed term, which is impossible.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{thm:th-exact}]
Take $q$ disjoint copies of the construction of Proposition~\ref{prop:th-bit}
at indices $0,\ldots,q-1$, with $\chi=1-w_a$ and the same $m$
throughout. Add one fresh squarefree monomial of degree $D$.
The last block has profile $\binom Dj$ and total $2^D$.
By Lemma~\ref{lem:th-disjoint} the offsets are
\begin{align*}
 K &=\binom DM +\sum_{a=0}^{q-1} A_a-2(2^q-1),\\
 K'&=2^D-2q+\sum_{a=0}^{q-1} B_a-2(2^q-1).
\end{align*}
The remaining term in each expression for the dimension is
$\sum_a 2^{a+1}w_a=2w(x)$. The fresh monomial guarantees two
nonempty blocks even when $q=1$. Its middle coefficient is even,
as complementation pairs the $M$-subsets without fixed points.
The lemma gives absolute irreducibility and total unimodularity,
and the formulas for all other orders follow by addition and
the endpoint convention.

The bit and rule counters and the additional block index take
logarithmic space. The logspace arithmetic in the proposition also
applies to the sums over $a$ by rescanning the machine descriptions
to compute $v,e_0,e_1$. All counts are ordinary counts of controls
or rules, not of accepted inputs. To prescribe $M$ one uses
$m=M-1$ with the extra nonreserve positions allowed in
Lemma~\ref{lem:th-forest}.
\end{proof}

\section{Space bounds for implicit rank and threshold tests}
\label{sec:th-upper}

The matrix in a threshold instance need never be written out.
We give an explicit proof of the rank bound so that the same
argument can be used beyond derivative matrices. For the rational
upper bound on sparse derivative dimensions see also Huang
\cite[\S2]{Huang}. A feature needed here is exactness in small
positive characteristic. The identity
$\operatorname{rank}(A)=\operatorname{rank}(AA^{\mathsf T})$
over the reals need not hold over the fields in our theorem.

\begin{proposition}[Implicit rank]\label{prop:th-upper}
Let an input of length $n$ specify an integer matrix $A$ of size
$u$ by $v$, with $u,v\le 2^{p(n)}$ and entries of bit length
at most $p(n)$ for a fixed polynomial $p$. Suppose the dimensions
and the entries at supplied indices can be computed in deterministic
polynomial space. Its rank over the rationals or over a prime field
of polynomial-bit characteristic can be computed in deterministic
polynomial space. For a specified characteristic the same answer
holds over any extension of the prime field.
\end{proposition}

\begin{proof}
The empty matrix has rank zero, so suppose both dimensions are
positive. First work over a prime field $F$. The next step uses
formal indeterminates, so no lower bound on $|F|$ is needed.

\paragraph{Separating a nonzero coefficient.}
Index rows and columns from one. Write
$D_s(t)=\operatorname{diag}(t^1,t^2,\ldots,t^s)$.
Form the bivariate polynomial
\[
 \Phi(y,t)=
 \det\!\big(I_u+yD_u(t) A D_v(t) A^{\mathsf T}\big).
\]
Expanding in principal minors and then using Cauchy--Binet gives
\begin{equation}\label{eq:th-wdet}
 [y^k]\Phi=
 \sum_{\substack{I\subseteq [u],\,J\subseteq[v]\\ |I|=|J|=k}}
    t^{\sum_{i\in I}i+\sum_{j\in J}j}\det(A_{I,J})^2 .
\end{equation}
Indeed the linear choice from the $y$ term in a specified subset
of rows forces the same principal subset of columns because the
remaining rows contribute the identity. The left diagonal weights
those rows and the intermediate diagonal weights the columns in
the Cauchy--Binet expansion. These are integer polynomial identities
and hold after reduction to $F$.

Let $r$ be the rank over $F$. Above $r$ every minor in
\eqref{eq:th-wdet} vanishes. At $k=r$ a pair of index sets gives
a nonzero minor if and only if they are respectively a row basis
and a column basis. For the less immediate direction write
$A=BC$ with $B$ of full column rank $r$ and $C$ of full row rank
$r$. For bases $I,J$ both $B_{I,*}$ and $C_{*,J}$ are invertible,
as their product must be. More explicitly, independence of the
rows in $A_{I,*}=B_{I,*}C$ forces $B_{I,*}$ to have rank $r$,
and independence in $A_{*,J}=BC_{*,J}$ forces the same for
$C_{*,J}$. Thus $A_{I,J}=B_{I,*}C_{*,J}$ is invertible.

There is a unique row basis of smallest sum of indices. Greedily
select independent rows in increasing order. In every prefix the
selected count is the rank of that prefix, at least the count
from any other independent set. The sorted indices of this basis
are consequently componentwise no larger than those of any other
basis, with a strict inequality somewhere for a different basis.
The same argument applies to columns. Their minimum pair contributes
a unique lowest power of $t$ at $k=r$. Its coefficient is nonzero
even in characteristic two. This proves
\[
 \deg_y \Phi=r .
\]
For $r=0$ the constant term gives this conclusion as well.
There is no requirement of noncancellation for intermediate values
of $k$. For example, over $\mathbb F_2$ the row matrix $(1,1)$
has zero product with its transpose. The weighted polynomial
$1+y(t^2+t^3)$ still has $y$-degree one.

\paragraph{Accessing coefficients.}
Let $N=u+v+2$. By \eqref{eq:th-wdet} the final degrees in $y,t$
are at most $N$ and $N^2$, respectively. A determinant of order
$u$ over a commutative ring admits a division-free arithmetic circuit
of size polynomial in $N$ and depth $O(\log^2 N)$ with binary
gates by Berkowitz \cite{Berkowitz}. Here one needs access to
its wiring on indices of length $O(\log N)$. We recall a version
of the construction to make this space issue explicit.

Given a square matrix $Q$ with first scalar entry $a$, remaining
first row $R$, remaining first column $C$ and trailing block $B$,
write $P_B(z)=\det(zI-B)$. In the formal Laurent series at infinity
one has
\[
 P_Q(z)=P_B(z)
 \left(z-a-\sum_{j\ge0}(RB^j C)z^{-1-j}\right).
\]
This follows by determinant elimination using the formal inverse
of $zI-B$, whose leading coefficient after extracting $z$ is the
identity. Retaining the nonnegative powers of $z$ uses only
$j\le \dim B-1$. Thus the descending coefficient vector of $P_Q$
is obtained from that of $P_B$ by multiplication by a rectangular
lower triangular Toeplitz matrix. Its first column is
\[
 (1,-a,-RC,-RBC,\ldots,-RB^{\dim B-1}C)^{\mathsf T},
\]
with only $(1,-a)^{\mathsf T}$ when $B$ is empty. The other
columns are downward shifts, truncated at the last position.
This exact identity uses only additions and multiplications of
entries.

Build the matrices for all trailing blocks independently. Each
power uses repeated squaring and selected products, and each matrix
product uses balanced sums of pairwise products. These operations
have depth $O(\log^2 N)$ in all for the construction of the
Toeplitz matrices. Apply their ordered product by a balanced product
tree to the singleton coefficient vector $(1)$ of the empty
block. This adds another $O(\log^2 N)$ depth. Extracting the constant
term with the appropriate sign gives the desired determinant.
The input matrix to this procedure is
$I_u+yD_u(t)AD_v(t)A^{\mathsf T}$, whose entries require just one
additional level of matrix products with explicit monomials.

The recursion for any one specified entry at a multiplication gate
uses the dimensions of the current blocks, a summation index and
the two indices of the requested entry. A trailing block is specified
by its first index, a power by its binary exponent, and a balanced
product by an interval of positions. Balanced sums need only their
index interval. Every such descriptor takes polynomial space in
$\log N$. In particular the circuit can be followed recursively
without allocating a matrix of size $N$.

At any gate request the coefficient of $y^i t^j$ by the following
recursion. Add or subtract the corresponding input coefficients at
linear gates. At a product gate accumulate the products of the two
requested coefficients with exponents
\[
 (i',j'),\qquad (i-i',j-j'),\qquad
 0\le i'\le i,\quad 0\le j'\le j.
\]
No negative powers occur in this circuit. The Laurent series above
only derived the Toeplitz identity. The counters need $O(\log N)$
bits and the running coefficient is reduced modulo the prime.
Depth-first evaluation thus uses polynomial space in the original
input length, including the workspace for the entry routine at a
leaf. Scanning $i,j$ through the final bounds finds the largest
$i$ with a nonzero coefficient. This completes the prime field
algorithm.

\paragraph{Characteristic zero.}
For an integer matrix every modular rank is bounded by the rational
rank. If the latter is positive choose one maximal nonzero minor.
By the determinant expansion its absolute value is at most
$r!\,2^{r p(n)}$. It therefore has fewer than
\[
 b=2+N\big(\lceil\log_2 N\rceil+p(n)\big)
\]
distinct prime divisors. We include a short reason that enough
primes of polynomial bit length are available. For any integer
$s\ge1$, each prime $\ell\le 2s$ occurs in $\binom{2s}{s}$ with
exponent at most $\lfloor\log_\ell(2s)\rfloor$. In the factorial
valuation formula the contribution of each power $\ell^j$ is
zero or one, by subtracting the two floors for $s$ from that for
$2s$. Consequently
\[
 \frac{4^s}{2s+1}\le\binom{2s}{s}\le (2s)^{\pi(2s)}
\]
where $\pi$ counts primes. Taking $s=(b+2)^4$ gives more than $b$
primes up to $2s$ by taking logarithms. This range has polynomial
bit length. Enumerate it with trial division and take the maximum
of the modular ranks. Some prime retains the chosen minor, and
when the rational rank is zero every modular rank is already zero.
This computes the rank in polynomial space. Extension invariance in
either characteristic follows immediately from the criterion by minors.
\end{proof}

\begin{corollary}\label{cor:th-complexity}
Fix a characteristic. On explicitly listed homogeneous multilinear
forms with all coefficients one, deciding whether the middle dimension
of an even-degree input is at least a binary threshold is
$\mathsf{PSPACE}$-complete under deterministic logspace many-one
reductions. The same assertion holds for total dimension. Hardness
persists with absolute irreducibility, total unimodularity at every
order, and the promise that the dimension is either the threshold
or exactly two less. For a decision problem the same form can
serve both tests, with separate thresholds.

Computing either dimension exactly is complete for deterministic
polynomial-space functions with polynomial output length under
logspace metric reductions.
\end{corollary}

\begin{proof}
Remove unused variables by indexing the distinct variable names
actually occurring. With $n$ such variables an order matrix can be
padded to a $2^n$ by $2^n$ matrix by using all masks, giving zero
to wrong sizes and non-disjoint choices. A scan of the monomials
tests whether the union occurs. Proposition~\ref{prop:th-upper}
computes each rank. Summing uses a counter of polynomial length,
since the total number of available row subsets over all orders
is at most $2^n$. No test of the additional promises is needed for
membership.

Given any polynomial-space language, take its characteristic
function as $w$ with $q=1$ in Theorem~\ref{thm:th-exact}.
The two thresholds are $K+2$ and $K'+2$. They depend only on the
reduction input and are printed together with the form. On
membership the corresponding dimensions attain the thresholds,
and on nonmembership they fall short by two. The reduction produces
instances satisfying all the promises.

For functions with polynomially many output bits, encode an output
string $z$ by the integer with binary representation $1z$ and
choose a known polynomial upper bound on this length. The leading
marker preserves zeros even at the start of $z$. A single exact
evaluation, subtraction of the appropriate known offset and
division by two recover that integer. These operations and removal
of the marker need only logarithmic workspace, with the input
available for regenerating offset bits. The same argument gives
the result for either evaluation.
\end{proof}

\begin{remark}
The counting formulas compute the offsets for the \emph{constructed}
forms from their generating descriptions. They give no general
algorithm for obtaining a useful offset from an arbitrary sparse
input. Similarly, the factor two is an integer change in rank.
A rank over a field of characteristic two is still an integer.
Reducing this integer modulo two would erase the change. The
threshold test compares the integers before any such reduction.
\end{remark}

\section{Reading the answer without an offset}\label{sec:cal}
The exact threshold calculation supplies two computable integers.
A reader of a bit of a dimension need not be given either of them.
We first arrange this for two measurements of the same form.
We then allow a different answer at every order in a prescribed
central interval.

\subsection{Three operations on the derivative profile}

Write
\[
 {\cal H}_P(X)=\sum_{i=0}^D h_i(P)X^i.
\]
Two elementary operations will be used repeatedly. For nonzero forms
$P,Q$ of the same positive degree on disjoint alphabets,
\begin{equation}\label{eq:sumprofile}
 {\cal H}_{P+Q}={\cal H}_P+{\cal H}_Q-1-X^D .
\end{equation}
At an interior order the matrix is a direct sum after deletion of zero
rows and columns. At either endpoint a nonzero vector has rank one.
For a squarefree monomial $u$ of degree $s$ on new letters,
\begin{equation}\label{eq:prodprofile}
 {\cal H}_{uP}=(1+X)^s{\cal H}_P .
\end{equation}
In fact the part of the differentiating set in $u$ requires exactly
its complement on the residual side. Every one of the resulting
blocks is a copy of an old matrix. These operations preserve total
unimodularity for multilinear unit-coefficient inputs. For a general
product on disjoint alphabets one would have tensor products instead
of copies, and the claim about minors would need a separate argument.

Third, consider a sum of two distinct squarefree monomials of degree
$D$ sharing exactly $t$ letters. Its profile is
\begin{equation}\label{eq:pair}
 2(1+X)^D-(1+X)^t(1+X^{D-t}).
\end{equation}
Factor the common letters and use both rules. In particular if
$D=2M$ and $0\le t<M$, the middle value of the pair is always
$2\binom{2M}{M}$ and its total is $2^{2M+1}-2^{t+1}$.
The case $t=0$ deserves attention. Even a disjoint pair loses two
endpoint dimensions. Changing from overlap zero to overlap $t$
decreases the total by $2^{t+1}-2$, not by $2^{t+1}$.
We use a fixed number of pairs and a reference overlap of $q$
so that the reference loss is divisible by $2^{q+1}$.

\subsection{A simultaneous logarithmic-space calibration}

\begin{theorem}[Two measurements of the same word]\label{thm:packing}
Let $w$ be a nonnegative polynomial-space output less than $2^q$,
with $q\ge1$ polynomially bounded and constructible in logarithmic
space. A deterministic logspace transducer produces a sparse
homogeneous multilinear form $P$ with unit coefficients and degree
$2M\ge 2q+4$, and nonnegative integers $A,B$, such that
\[
 h_M(P)=2^{q+1}A+2w,\qquad H(P)=2^{q+1}B+2w .
\]
The form is absolutely irreducible, all its derivative matrices are
totally unimodular and the identities hold simultaneously over every
field. All the other orders are computable from the construction
without evaluating $w$.
\end{theorem}

\begin{proof}
Start with Theorem~\ref{thm:th-exact} and pad the tape to a common
size. For each $0\le a<q$ prepare an additional copy of the block
of Proposition~\ref{prop:th-bit} on fresh variables with $a$ reserve
cells. Here the machine returns a fixed flag. It can run a program
which reads a flag encoded by a single preserving transition. Both
outcomes have identical background counts. Changing its answer
from zero to one decreases both the middle and the total by
$2^{a+1}$ and leaves all other orders unchanged. These are actual
summands of the output, one per bit, with their choices to be
specified. Include also $q$ fresh pairs as in \eqref{eq:pair} with
reference overlap $q$. Take $M\ge q+2$.

In the reference choices the two values are $E+2w,E'+2w$.
The integers $E,E'$ are obtained by adding known offsets and using
\eqref{eq:sumprofile} once for each joining of summands. They are
even. For the middle this follows also by working modulo two, where
the middle matrix is alternating. For the total it follows by
symmetry and middle parity.

Let $u$ be the least residue of $E/2$ modulo $2^q$. Set the extra
flags to the bits of $u$ in increasing order. This changes the two
offsets to $E-2u,E'-2u$. Let $v$ be the least residue of
$(E'-2u)/2$ modulo $2^q$. For each set bit $a$ of $v$ change the
overlap of pair $a$ from $q$ to $a$. Its contribution to the change
in the total is $2^{q+1}-2^{a+1}$, and its middle contribution
does not change. The new offsets are thus
\[
 E-2u,\qquad E'-2u+2^{q+1}\operatorname{popcount}(v)-2v .
\]
Both are divisible by the required power. Since the dimensions are
nonnegative and $0\le 2w<2^{q+1}$ the quotients are nonnegative.

The construction uses only the explicit counts, polynomially many
additions, shifts, selections of bits and fresh-letter indexing.
Logspace transducers are closed under composition by recomputation
of requested output symbols. The two successive selections here have
constant nesting depth. In particular neither the new flags nor the
overlaps are chosen by computing the desired word. The profile rules
give the assertion on minors, and Lemma~\ref{lem:th-disjoint} gives
irreducibility.
\end{proof}

\begin{corollary}\label{cor:metric}
On sparse homogeneous multilinear forms with unit coefficients,
computing either dimension is complete for polynomial-space functions
of polynomial output length under logspace metric reductions. The bit
of weight two of either dimension is PSPACE-complete under logspace
many-one reductions, even with the restrictions of
Theorem~\ref{thm:packing}.
\end{corollary}
\begin{proof}
Read bits of weights $2,4,\ldots,2^q$ of the answer. A leading marker
encodes the length if output lengths vary. For decision use $q=1$.
Membership follows from Proposition~\ref{prop:th-upper}, since each
matrix has at most $2^n$ rows and columns for $n$ letters, and the
sum of the row counts is $2^n$. A fixed field can be replaced by its
prime field in computing these ranks.
\end{proof}

For example, if $q=3$ and the answer is five, the two dimensions
end in $1010$ in binary, regardless of how many configurations the
decider visits. The low zero in this convention has a structural
explanation. At positive even degree every diagonal entry of the
squarefree middle matrix is zero. Over characteristic two its rank
is even, and total unimodularity makes this rank independent of the
field. Thus one cannot simply shift the conclusion down by one bit
while retaining these promises.

\subsection{A change of one occurrence}\label{sec:flag}

\begin{theorem}\label{thm:flag}
Equality of apolar Hilbert functions of two sparse homogeneous
multilinear unit-coefficient inputs is PSPACE-complete. The same
holds for equality of lengths and for coordinatewise comparison.
Hardness holds for absolutely irreducible pairs on the same alphabet
whose lists differ in just one variable of one monomial. All
derivative matrices are totally unimodular. Only the middle entry
can differ, and its change is zero or two.
\end{theorem}
\begin{proof}
Use a decider whose output on an input and flag $b$ is $bw(x)$,
where $w$ is any polynomial-space predicate. Apply the one-bit
construction with the complementary acceptance convention. Build
both flag initializations into the program. After the reserve scan
a private control reads a designated blank bit, preserves it and
enters either of two phase-one controls $u_0,u_1$. The next rule
from each checks that blank bit and enters a phase-zero routine
writing its own flag. On a wrong bit the initialization can simply
stop. All these controls and rules except the choice of successor
of the first transition occur in both versions. The acyclic prefix
does not affect termination on arbitrary configurations. The two
possible successors occur elsewhere by saturation.

In the polynomial the only modified term is the successor term of
one preserving rule. Its state label changes from $Z_{u_0}$ to
$Z_{u_1}$. The number of rules of either kind and the controls are
unchanged, so the two middle ranks are $K,K+2w(x)$, with identical
noncentral ranks. Include the same disjoint monomial in both forms.
For equality or comparison in the direction testing vanishing use
a decider for the complement of the desired language. Membership
follows by iterating the rank procedure. There is no need to apply
the offset calibration separately to the two inputs.
\end{proof}

\section{Independent outputs at a sequence of orders}\label{sec:band}

The preceding calculation changes the middle value while keeping
the other entries fixed. Multiplying by a monomial spreads this
change with binomial coefficients. We show that the resulting
dependencies can be inverted over the integers. In particular, the
symmetry of the Hilbert function is compatible with independently
programmable changes on a polynomial number of orders.

\begin{theorem}[Central interval]\label{thm:band}
Let $s,q$ be polynomially bounded, computable in logarithmic space,
with $s\ge0$ and $q\ge1$. Suppose
\[
 0\le w_j(x)<2^q\qquad (0\le j\le s)
\]
are uniformly computable in polynomial space. In deterministic logarithmic space
one can construct a single sparse homogeneous multilinear form $P$
of degree $2M$, $M>s+1$, and integers $A_0,\ldots,A_s$ with
\[
 h_{M-j}(P)=h_{M+j}(P)=2^{q+1}A_j+2w_j(x)
 \qquad(0\le j\le s).
\]
The coefficients are one, all derivative matrices are totally
unimodular and the form is absolutely irreducible over every field.
Outside the displayed interval the entire profile is polynomial-time
computable from the construction. One can also construct a second
form of the same degree and properties with exactly the same profile
except that every $2w_j(x)$ is replaced by zero.
\end{theorem}

\begin{proof}
For $0\le i\le s$ start a separate construction at degree $2(M-i)$,
and multiply its form by a fresh squarefree monomial of degree $2i$.
A change by $2z_i$ confined to its original middle adds
\[
 2z_i X^{M-i}(1+X)^{2i}
\]
to the global profile. Its coefficient at $M-j$ is $2U_{ji}z_i$,
where
\[
 U_{ji}=\begin{cases}
 \binom{2i}{i-j}& j\le i,\\
 0& j>i .
 \end{cases}
\]
The integer matrix $U$ is upper triangular with diagonal one.
In particular it remains invertible modulo every modulus, including
every power of two.

\paragraph{Preparing the signed outputs.}
Let $z=U^{-1}w$. These signed numbers have a polynomial bit bound
known before any computation of $w$. Indeed, in back substitution
each step increases the running maximum of the absolute values
and $2^q$ by a factor of at most $1+(s+1)4^s$. Take
\[
 b=q+(s+1)(2s+\lceil\log_2(s+2)\rceil+1)+2.
\]
Then $|z_i|<2^{b-1}$, and $v_i=2^{b-1}+z_i$ is an unsigned
$b$-bit output of a fixed polynomial-space program given $x,i$.
This program may compute the whole vector by back substitution,
using polynomial space. The reduction itself never runs that
program to obtain the vector. An external flag can instead select
the constant word $2^{b-1}$ in the very same program. Use the
flag convention of Section~\ref{sec:flag} in each bit block, so
the backgrounds agree for both choices.

\paragraph{Synchronizing degrees.}
Choose $M$ so large that even $M-s-1$ is a sufficient tape width
for this program, for the $b$ bits, and for the auxiliary programs
below. The space bound for computing $z$ depends on $s,q$ and the
original programs, independently of $M$. The arbitrary padding of
the forest permits all $s+1$ tape widths. Apply
Theorem~\ref{thm:th-exact} to each $v_i$, then multiply by the stated
monomial. The difference from using the constant word in block $i$
is exactly the change computed above. Sum the blocks on disjoint
alphabets. The difference on the prescribed interval is $2Uz=2w$.
Elsewhere the difference is zero. The constant-word profile at this
stage is efficiently known, including its noncentral entries.

\paragraph{Making the reference values even.}
Add a disjoint copy of the constant-word construction to both
versions. This doubles the reference values at all interior orders.
For each $i$ and $0\le a<q$ include two additional bit blocks
as in Proposition~\ref{prop:th-bit} of initial degree $2(M-i)$,
again multiplied by separate fresh monomials of degree $2i$.
Start both at answer zero and leave one of each pair fixed.
All interior reference ranks are still even. Write $E_j$ for
these known reference ranks at $M-j$.
The purpose of duplication is to avoid any assumption on the parity
of the off-middle entries of an individual block.

\paragraph{Simultaneous calibration.}
Solve
\[
 Uu\equiv (E_j/2)_{j=0}^s\pmod{2^q}
\]
by back substitution, choosing $0\le u_i<2^q$. Set the variable
flags in group $i$ to the bits of $u_i$, in both versions.
This subtracts $2(Uu)_j$ at coordinate $M-j$ and its reflection.
Consequently the new reference ranks are multiples of $2^{q+1}$.
The calibrated difference still equals $2w$ in the indicated
coordinates, as an integer identity. No other order changes in
this last step. In particular the desired $A_j$ are computable
by exact integer division from the new reference values.

All loops have polynomial length and all background ranks have
polynomial bit length. To establish the logspace bound on the reduction we give the inverse
coefficients explicitly. In the Laurent polynomial ring put
$T=X+2+X^{-1}$ and $L_0=1$, $L_j=X^j+X^{-j}$ for $j>0$.
The columns of $U$ are the expansions of $T^i$ in the $L_j$.
The formal series identity
\[
 \sum_{j\ge0} L_j y^j=
 \frac{1-y^2}{(1+y)^2-Ty}
\]
follows from two geometric series. Extracting the coefficient
of $T^i$ gives $(1-y)y^i/(1+y)^{2i+1}$.
Consequently for $j\ge i$,
\[
 (U^{-1})_{ij}=(-1)^{j-i}
 \left(\binom{i+j}{j-i}+\binom{i+j-1}{j-i-1}\right),
\]
where the second summand is omitted at $i=j$. The displayed inverse
restricts to the finite matrix because the expansion of $L_j$ has
degree $j$. Thus the choices $u$ can be obtained by iterated sums
of explicit products of binomial coefficients with the known
backgrounds. Equation~\eqref{eq:prodprofile} computes those
backgrounds by one more such sum. The uniform arithmetic bound
used for Theorem~\ref{thm:th-exact} applies at constant composition
depth. Signed sums use separate positive and negative parts.
The flag bits and the quotients $A_j$ are therefore printable in
logarithmic space. Equations \eqref{eq:sumprofile}
and \eqref{eq:prodprofile} prove total unimodularity throughout,
and the final disjoint sum gives absolute irreducibility.
\end{proof}

\begin{example}[Three independent positions]
At $s=2$ the matrices are
\[
 U=\begin{pmatrix}1&2&6\\0&1&4\\0&0&1\end{pmatrix},
 \qquad
 U^{-1}=\begin{pmatrix}1&-2&2\\0&1&-4\\0&0&1\end{pmatrix}.
\]
For $w=(3,1,2)^{\mathsf T}$ we have $z=(5,-7,2)^{\mathsf T}$.
In the middle the change is $2(5-14+12)=6$. One degree away it
is $2(-7+8)=2$, and two degrees away it is $4$. There are no
negative polynomial coefficients. The negative seven is the
difference between two nonnegative outputs fed into the same
family of forms.
\end{example}

\begin{corollary}[Independent tests on one input]
For any polynomial-size list of instances of a fixed PSPACE
language, one sparse form records their membership bits at the
positions of weight two in consecutive orders ending at the middle.
There are explicit even thresholds at those orders with the value
either equal to the threshold or two below it. The construction uses logarithmic space. Conversely a polynomial-length list of specified
bits of the Hilbert function of a sparse multilinear form can be
computed in polynomial space.
\end{corollary}
\begin{proof}
Use $q=1$ and put the threshold at $4A_j+2$.
For the converse reuse the space of the implicit rank procedure.
\end{proof}

\begin{corollary}[Prescribed differences]
Every symmetric list of even integer changes in the central interval
whose entries have polynomial bit length and are uniformly
polynomial-space computable is the difference of two such profiles,
with no changes outside that interval.
\end{corollary}
\begin{proof}
Take half the list on one side including its centre. The proof of
Theorem~\ref{thm:band} through synchronization applies also to a
signed input vector, since the bound used there is on absolute
values. Use the same positive translation for both versions and
omit calibration. Add a common disjoint monomial if needed.
\end{proof}

This difference theorem gives no prescription of a freely chosen
absolute Hilbert function. For instance the two constructed forms
always have the same endpoint ranks. The size of the background
in the interior is part of the construction. It is essential also
that the degree can grow. For a fixed degree, explicitly writing
all rows and columns on a given alphabet takes polynomial time.

\subsection{A separate word in the total dimension}

The reflection symmetry creates an arithmetic issue if one wants
the total to carry an additional independent answer. In the
difference construction each noncentral change contributes twice
to the total. We can use this observation to encode another word
by leaving one more pair of orders available.

\begin{theorem}\label{thm:independent}
With the hypotheses of Theorem~\ref{thm:band}, let
$0\le w_*<2^q$ be one further polynomial-space output. There is a
deterministic logspace construction with the same coefficient,
irreducibility and minor conditions, satisfying
\[
 \begin{aligned}
 h_{M-j}(P)=h_{M+j}(P)&=2^{q+2}A_j+4w_j
                      &&(0\le j\le s),\\
 H(P)&=2^{q+2}B+4w_* .
 \end{aligned}
\]
All the displayed higher parts $A_j,B$ can be printed by the
reduction. The two adjacent orders at distance $s+1$ from the
middle are reserved for balancing. Every order farther out is
computable from the reduction data.
\end{theorem}

\begin{proof}
The assertion about $B$ is an integer identity,
so we must control carries. If a nonnegative residue were used for
the balancing word, a carry into $B$ could depend on the output.
We therefore return to the signed construction in
Theorem~\ref{thm:band}.

On the half interval of radius $s+1$ ask for the changes $2v_j$
from a reference form, where
\[
 v_j=2w_j\ (0\le j\le s),\qquad
 v_{s+1}=w_*-w_0-2\sum_{j=1}^s w_j .
\]
This uses polynomially many bits. For instance the absolute values
are less than $2^{q+2+\lceil\log_2(s+2)\rceil}$, a bound that can
be used in the translation of the signed inverse coefficients.
With $M>s+q+3$, construct the two forms through the duplication
step of that proof. Their difference in total length is exactly
\[
 2v_0+4\sum_{j=1}^{s+1}v_j=4w_* .
\]
Now calibrate the reference interval modulo $2^{q+2}$ by using
$q+1$ flag positions per group in the same proof. Both versions
use the same flags, so neither the differences nor the preceding
integer identity change.

There remains a possible total offset from orders outside this
interval. To both versions append $q+1$ disjoint pairs of monomials
of degree $2M$ as in \eqref{eq:pair}. Their reference overlap is
$q+1$. We must account for the contributions of these pairs to the
interval itself. For each order $j'$ in the interval every such
pair contributes exactly $2\binom{2M}{j'}$, since
$q+1<M-(s+1)$. Accordingly include those known even contributions
in the reference vector \emph{before} solving for the flags.
They are independent of all the eventual overlap choices.

With those flags in place, let $E$ denote the total of the
reference version including the pairs. It is known and even.
For each set bit $a$ of $(E/2)\bmod 2^{q+1}$ decrease the
corresponding overlap to $a$. Each change adds $2^{q+2}-2^{a+1}$
to the total without affecting any selected order or either
balancing order. This makes the reference total divisible by
$2^{q+2}$. Its quotient is $B$. The integer identity for the
difference gives the required exact answer. All added operations
have constant composition depth over the logspace calculations
already proved.
\end{proof}

For example, one may require the middle to answer a quantified
formula and the total to answer an unrelated quantified formula.
Both answers now occupy the bit of weight four. With the remaining
orders determined in advance, reflection would instead force a
linear relation between the measurements. The balancing orders
are where the construction accommodates that relation.

\section{Integral data in the middle derivative matrix}\label{sec:sm}

The rank of a matrix over every field still leaves room for different
integral behaviour. For example, the one by one matrices $(2)$ and $(8)$
have equal ranks over every field. Modulo four, multiplication by the
former has image of order two, whereas multiplication by the latter is
zero. We will control the entire list of finite cyclic summands of a
cokernel. A further requirement is that \emph{all} the torsion occur at
one derivative order.

Write $\mathbb Z$ for the integers. For an integer matrix $C$ let
\[
 \mathcal T(C)=\operatorname{tors}\bigl(\operatorname{coker} C\bigr)
\]
where the matrix acts on columns. Two matrices, possibly rectangular and
of different sizes, will be called equivalent for torsion if their groups
$\mathcal T$ are isomorphic. We write $C\sim C'$ in this case. In Smith
normal form this retains exactly the positive invariant factors greater
than one, in divisibility order. Left and right unimodular changes,
transposition, adjoining identity summands and adjoining zero rows or
columns preserve this equivalence. For background on the uses of this
equivalence in combinatorics see Stanley \cite{StanleySmith}.

Here are the conventions on input size. There is a fixed matrix family
$A(x)$ indexed by binary strings. On input $x$ of length $s$ the dimension
and the magnitudes of the entries are at most $2^{p(s)}$ for a fixed
polynomial $p$. There are fixed polynomial-space algorithms for the
dimension and for an entry given $x$ and its two binary indices.
We include the dimension algorithm even when a convenient upper bound
on the dimension is known, so that genuinely unused index strings can
be recognized. The algorithms are part of the specification of the family.
In particular we can choose space bounds for them once and for all.

For a homogeneous multilinear form $P$ of degree $D$ on variables indexed
by a finite set $\mathcal X$, denote the coefficient of the product on $U$
by $p_U$. We use the rectangular matrix
\[
 C_j(P)_{I,J}=
 \begin{cases}
 p_{I\cup J}& I\cap J=\varnothing,\\
 0&\text{otherwise},
 \end{cases}
 \qquad |I|=j,\quad |J|=D-j .
\]
Its rows are the order-$j$ squarefree derivatives, written as coefficient
vectors. Repeated derivatives in one variable give zero, so dropping them
does not affect the torsion or rank. The transpose is $C_{D-j}(P)$.

\begin{theorem}[Integral realization]\label{sm:main}
Suppose $A(x)$ satisfies the bounds above, is symmetric and has even
diagonal. A deterministic logspace transducer, fixed for this family,
prints a list of polynomially many distinct monomials of a form $P_x$.
Their sum is homogeneous of even degree $2k$, multilinear and absolutely
irreducible over every field. Every listed coefficient is one. Over the
integers
\[
 C_k(P_x)\sim A(x),
 \qquad C_j(P_x)\text{ is totally unimodular whenever }j\ne k .
\]
The parameters $k$ and the number of variables are polynomially bounded
in $s$. Neither the number of unit factors nor the nullity in the middle
is prescribed.
\end{theorem}

The input bound concerns the lengths of the binary indices. For example,
a matrix of order $2^s$ with entries of $s$ bits can fall within this
theorem, even though the transducer could never print the matrix entry
by entry. The output has no implicit coefficient oracle. The monomial
list itself is short.

The construction uses the local rule monomials of Huang
\cite[Section~3]{Huang}. In the computation of a rank threshold, one needs
to know how much rank is present before a distinguished relation is
inserted. Here we can discard any number of unit pivots. In exchange we
must perform the elimination integrally, with the correct relative signs
of all surviving relations. We implement an entire multiset of relations
by \emph{one} monomial. Two aspects of the method will be useful below.
First, several different computations may end with exactly the same
output. Second, complementary subsets in a derivative matrix enforce a
matching even when the subsets fail to describe valid computations.
We will isolate those spurious matches before doing any elimination.

\subsection{Reading an integer matrix as a list of pairs}

We reduce the desired matrix to the simplest integral contributions
possible. For this purpose set
\[
 [u,v]=e_ue_v^{\mathsf T}+e_ve_u^{\mathsf T}
\]
in a coordinate space with a basis indexed by names. Thus
$[u,u]=2e_ue_u^{\mathsf T}$. All names used for a given input will be
binary strings of the same length, including a tag.

\begin{lemma}\label{sm:address}
There are polynomial lengths $b,c$ and two functions
$u,v\colon\{0,1\}^b\to\{0,1\}^c$ depending on $x$ and computable in
polynomial space, such that
\[
 \sum_{a\in\{0,1\}^b}[u(a),v(a)]\ \sim\ A(x).
\]
The lengths may be chosen to depend only on the input length.
\end{lemma}

\begin{proof}
Let $P^+$ denote the entrywise positive part of $A=A(x)$. In a strictly
upper triangular position let $N_{ij}=\max(0,-A_{ij})$, on the diagonal
let $N_{ii}=\max(0,-A_{ii})/2$, and put zero below the diagonal.
Then $A=P^+-N-N^{\mathsf T}$. Form the nonnegative symmetric matrix
\[
 A'=\begin{pmatrix}
 P^+&1&N\\
 1&0&1\\
 N^{\mathsf T}&1&0
 \end{pmatrix},
\]
where the ones denote identity matrices of the same size as $A$.
The lower right two by two block $Q$ interchanges two summands, hence
$Q^{-1}=Q$ over $\mathbb Z$. Multiplication by integral block triangular
matrices with identity diagonal eliminates the off-diagonal rectangle
$R=(1\ \ N)$ and its transpose. The remaining top block is
$P^+-RQ^{-1}R^{\mathsf T}=A$. In particular $A'\sim A$, and $A'$ still
has even diagonal. Dimension and entry access are of the required type.

Partition an address into three fixed-width fields encoding a candidate
pair of indices $i,j$ and a nonnegative counter $h$. They are wide enough
to represent every required index and repetition. For valid indices
$i<j$ and $h<A'_{ij}$ produce the two corresponding names in a common
index namespace. For $i=j$ use $h<A'_{ii}/2$. Each other address, including
all $i>j$, produces two fresh names, one tagged left and one tagged right,
with the whole address appended to the tag. Use uniform zero padding.
The unused addresses thus add disjoint blocks
$\left(\begin{smallmatrix}0&1\\1&0\end{smallmatrix}\right)$.
The remaining named matrix is $A'$ up to isolated indices. These add
only zero factors. The tests and the name production use polynomial
space, as claimed.
\end{proof}

For example, addresses producing $(u,v),(u,v),(v,v)$ contribute the
matrix
\[
 \begin{pmatrix}0&2\\2&2\end{pmatrix}
\]
on the two participating names. It has two invariant factors equal to
two. The repeated occurrence of $(u,v)$ and the coincidence at $(v,v)$
will have different computational origins. Neither requires a coefficient
two on the printed list.

\subsection{A forest with complementary starting configurations}

We give some detail about the time limit and the first few steps of the
machine. The defect to be prevented here involves subsets of a tape
rather than genuine configurations. An ordinary implementation which
checks correctness only on complete tapes would not suffice.

Take $m\ge2$ binary cells including an address register of length $b$,
a name register of length $c$, scratch space and a clock. A control is
a label prescribing a cell to inspect and, for each permitted bit there,
an instruction writing a bit and changing control. Controls may also
halt. A configuration consists of a control and all $m$ bits, and one
step is an edge directed toward its successor. We write $s_0,t_0$ for
private starting controls and $o$ for a common terminal control.
The two prescribed tapes at the starting controls are
\[
 \tau_s(a)=(a,0,\ldots,0),\qquad
 \tau_t(a)=\overline{\tau_s(a)}
\]
where the bar complements \emph{every} bit, including those of the
clock. The tape $\sigma(w)$ consists of the name $w$ in the name
register and zeros elsewhere.

\begin{lemma}\label{sm:forest}
There is a polynomial-size rule list, printable in deterministic
logspace, with the following properties.
\begin{enumerate}
\item On complete configurations the undirected rule graph is a forest.
Each component has a unique sink. The paths from $(s_0,\tau_s(a))$ and
$(t_0,\tau_t(a))$ lead respectively to $(o,\sigma(u(a)))$ and
$(o,\sigma(v(a)))$.
\item The controls have phases zero and one. All steps change phase and
$s_0,t_0,o$ have phase zero.
\item Each program starts with its own inspection of the entire tape.
At each address cell either value is permitted. At every other cell only
the prescribed starting value is permitted. For each allowed value the
program flips it and flips it back through a private intermediate control
specific to that value and position. Only the successful end of the
inspection leads to the computation. The inspection has no other
entrances.
\end{enumerate}
\end{lemma}

\begin{proof}
Use disjoint copies of the two fixed polynomial-space algorithms, with
the second interpreting complemented input and restoring standard blank
work cells following inspection. Initialize $x$ using a sequence of
writes depending on its bits. At termination move the result to the
common register format, clear all other cells, and pass to $o$. Use
separate controls up to this last step. The computation of a given name
on a prescribed tape always terminates.

To arrange termination on arbitrary complete configurations, first
consider the simulator without its clock. A configuration of that
simulator consists of polynomially many bits and one of polynomially many
controls. The number of steps in a terminating deterministic run is
bounded by its number of configurations, because repetition would force
an infinite run. Use a counter wider than the binary logarithm of this
bound by at least two bits. Start at zero and increment once per simulated
step, ending on overflow. The simulated work steps never touch the
counter. Unroll each increment as a finite carry scan including the
return to the next simulation boundary. An arbitrary configuration inside
such a scan can complete at most one partial increment before reaching a
boundary or halting. From then on every completed simulated step consumes
one increment. The initial inspection, initialization and final clearing
are finite scans without backward jumps. Place deliberate halts after
overflows and illegal instructions. This gives termination from every
complete configuration.

For the inspections use exactly the two flips specified in the statement.
For other steps split each allowed transition in two through a fresh
control. First perform the write and then verify and preserve the written
bit, entering the original destination. All original controls have phase
zero and all fresh controls phase one. An arbitrary complete tape at the
fresh control either halts or reaches an original control in one step.
Thus the split program still terminates. Each vertex has at most one
outgoing edge. An undirected cycle would require an outgoing edge on the
cycle from every vertex of that cycle, which would produce a directed
cycle. Likewise every edge joins vertices with the same eventual sink,
which proves uniqueness in each component.

For uniformity, a fixed finite alphabet can be represented by constant
width binary blocks and a fixed number of head locations can be recorded
in the control. Each operation reading a block is a fixed finite tree of
one-bit inspections. The numbers of positions, clock positions and
controls are polynomially bounded with known bounds. Tuples of these
indices can be enumerated by logarithmic-space counters, with the same
enumeration repeated when a destination label must be found. The input
bits for the initialization are available by rescanning $x$. In
particular the transducer prints no execution trace. It emits the local
rules which would perform the computations of Lemma~\ref{sm:address}.
\end{proof}

The common sink control is deliberately different from a common sink
configuration. Only the latter implies identification of two named
coordinates. On the specified starts equality of the names is equivalent
to membership in the same undirected tree.

\subsection{The polynomial and the small minors}

For cell $i$ introduce two letters $\ell_{i,0},\ell_{i,1}$. Write
$\mathcal L$ for all $2m$ tape letters and put
\[
 R_i=\prod_{h\ne i}\ell_{h,0}\ell_{h,1}.
\]
For a control $v$ take a letter $Z_v$. For each rule
$\rho=(v,i,b,v',b')$ use two private letters $W_\rho,y_\rho$.
With $k=m+1$ put
\begin{equation}\label{sm:form}
 F=\sum_\rho W_\rho y_\rho R_i
       (Z_v\ell_{i,b}+Z_{v'}\ell_{i,b'})
    +Z_{s_0}Z_{t_0}\prod_{\ell\in\mathcal L}\ell .
\end{equation}
Each monomial has degree $2m+2$. The two endpoints of a rule use
different controls by phase, different rules use different private
letters, and the last term is the only one containing two control
letters. Thus there are no repeated monomials. In particular the
exponentially many addresses do not occur explicitly.

Call a $Z$ or $W$ letter a marker. Group the rows and columns of
$C_j(F)$ by their numbers of markers. Every term of $F$ has exactly two
markers. Up to permutations and zeros this gives separate blocks for
$(0,2),(1,1),(2,0)$. When both markers occur on the same side, that
side determines at most one monomial. In fact $W_\rho$ and the control
specify the endpoint uniquely, and two controls can occur only in the
last term. For a fixed such index the opposite index is then forced.
A matrix with at most one nonzero per row or at most one per column,
each nonzero equal to one, is totally unimodular by expansion of minors.

Group each side of the $(1,1)$ block by the marker type, control first.
We get
\begin{equation}\label{sm:split}
 \begin{pmatrix}
 B_j&M_j\\ M_{2k-j}^{\mathsf T}&0
 \end{pmatrix}.
\end{equation}
The first block $B_j$ is a partial matching. A row $Z_{s_0}I$ with
$I\subseteq\mathcal L$, $|I|=j-1$, is matched to the column
$Z_{t_0}(\mathcal L\setminus I)$, and the same holds with the two
controls exchanged. There are no other entries of $B_j$.

A column of $M_j$ carries its rule label and can have at most two
endpoints since that rule occurs in two monomials. If it has two, their
phases are opposite. Sign the control rows by phase. In a square minor,
a column with at most one surviving entry permits expansion. If every
column has two surviving entries, the row sum is zero. Induction gives
total unimodularity, including the parts indexed by subsets that have
no meaning as tape assignments.

\begin{lemma}[Isolation of incorrect starts]\label{sm:invalid}
Use the bipartite support graph of $M_j$, joining each rule column to
its one or two incident state rows. A component meeting a row of the
matching $B_j$ can meet a second such row only if $j=k$ and both rows
are prescribed complete starts. The components containing prescribed
complete starts are incidence graphs of genuine configuration trees.
\end{lemma}

\begin{proof}
A state row containing a private letter $y_\rho$ can only occur when
the column does not contain that letter. Every other row of that column
then also contains it. No such component meets $B_j$. Thus we consider
pure tape rows $Z_v I$.

For a rule reading $b$ and writing $b'$ at $i$, an incident source row
can include at most the literal $\ell_{i,b}$ from that cell. When it
includes that literal, the column contains neither literal from $i$,
so the opposite row carries $\ell_{i,b'}$ with the other cells
unchanged. If the source row contains neither literal, the column must
include $\ell_{i,b}$. The second endpoint is then possible only for
$b=b'$, and the cell stays empty. With two literals in the row the
rule cannot be used at all. These observations apply also to traversal
from the target endpoint, interchanging $b$ and $b'$.

Consequently complete rows have exactly the incidence relation of the
complete configuration graph, with no adjacent singletons or malformed
rows. On any other starting row, consider its first inspection defect.
Before the defect the two-flip paths are reversible and unique in the
support graph. Indeed the value in a checked cell determines which
private intermediate control the reverse path must use. In particular
one cannot return by a different path to a different starting row.
At the defect a doubled cell or a forbidden work bit gives no forward
step. An empty cell gives only singleton columns because the first
inspection step flips the bit. This is why a pair of flips was used
instead of a preserving read. There is no entrance from the later
computation. This proves isolation, also when a missing and a doubled
cell compensate to give middle size. Finally a complete row has exactly
$m$ literals, forcing $j=k$.
\end{proof}

Apply the same analysis to the transposed incidence block in
\eqref{sm:split}. Complementation exchanges exactly the permitted starts
at $s_0$ and $t_0$, including the work and clock bits. All other matching
edges join private components on opposite sides of the block matrix.
Each such component is incident to at most one matching edge. A single
unit entry joining two otherwise disjoint totally unimodular blocks
preserves total unimodularity. To see this, separate a square minor into
its selected rows and columns from each block. If the first block has
as many selected rows as selected columns, the joining entry cannot
participate in a nonzero permutation term. If it has one extra selected
row and the joining entry goes from this block to the second, every
nonzero term must use that entry. In the latter case delete its row and
column. Either way one obtains up to sign a product of minors of the
two blocks. All other imbalances give zero, after transposing if needed.
This argument includes isolated vertices as blocks with one side empty.

For $j\ne k$ there are no valid starts on either side. This proves the
off-middle assertion. At $j=k$ it also removes from consideration every
component with a malformed or incorrectly initialized outer row. Its
Smith factors can contribute only units and zeros.

\subsection{Integral elimination on the remaining trees}

We state the elimination explicitly because a change of basis over the
rationals could destroy the desired conclusion at a prime.

\begin{lemma}\label{sm:eliminate}
Let $M$ have integer entries and all its nonzero invariant factors equal
to one. Let $Y$ be a matrix whose columns are a basis over $\mathbb Z$
of $\ker M^{\mathsf T}$. For any integral symmetric $B$ of the appropriate
size,
\[
 \begin{pmatrix}B&M\\M^{\mathsf T}&0\end{pmatrix}
 \ \sim\ Y^{\mathsf T}BY .
\]
\end{lemma}
\begin{proof}
Unimodular changes on the two families of coordinates give
$U^{\mathsf T} M V$ equal to a rectangular identity of size the rank,
with zeros elsewhere. The trailing columns of $U$ form an integral basis
of $\ker M^{\mathsf T}$ since $U$ is unimodular and $V$ invertible.
Change this trailing basis to $Y$. Apply the resulting changes by
congruence to the displayed matrix. After moving the paired pivot
coordinates to the front and dropping zero rows and columns, the matrix
has the form
\[
 \begin{pmatrix}
 D&1&E\\
 1&0&0\\
 E^{\mathsf T}&0&Y^{\mathsf T}BY
 \end{pmatrix}.
\]
The first two diagonal groups together have inverse
$\left(\begin{smallmatrix}0&1\\1&-D\end{smallmatrix}\right)$.
In particular the Schur correction on the third group vanishes, and
all elimination operations are integral. This proves the claim.
\end{proof}

\begin{proof}[Completion of the proof of Theorem~\ref{sm:main}]
Keep the components of $M_k$ meeting valid starts, with their transposes.
Both copies have the same set of relevant trees, because each valid
start has a valid matched partner. The rest consists of the totally
unimodular pieces established above. For a retained tree the unsigned
incidence matrix has transpose kernel generated by the vector assigning
$(-1)^{\operatorname{dist}(v,o')}$ to a configuration $v$ at undirected
distance $\operatorname{dist}(v,o')$ from its sink $o'$. Indeed along
each edge the values add to zero and the value at the sink is arbitrary
in $\mathbb Z$. Using one such column per tree gives the basis $Y$
in Lemma~\ref{sm:eliminate}. The Smith hypothesis follows from total
unimodularity, since a full-rank minor of the rank size is a unit.

A retained tree is determined by its output name. Every valid start in
it has value $+1$ in the chosen basis vector by the phases in
Lemma~\ref{sm:forest}. For each address the row and column at its two
starts are matched in both directions. Hence
\[
 Y^{\mathsf T} B_k Y
   =\sum_{a\in\{0,1\}^b}[u(a),v(a)]
\]
with isolated unused names omitted, where $B_k$ is restricted to these
trees. If the names coincide, the two directed entries both contribute
to the diagonal. This verifies the factor two integrally, including the
information that would disappear on immediate reduction modulo two.
Lemmas~\ref{sm:address} and \ref{sm:eliminate} give $C_k(F)\sim A(x)$.

Finally add to $F$ one product of $2k$ fresh letters. At each interior
order its matrix is a complementary-subset permutation block, with
additional zero rows and columns for mixed indices. At the endpoint
orders the matrix is a single row or column with entries zero or one.
Thus the asserted conclusions persist. A factorization into nonconstant
polynomials over any field would partition the occurring variables
between the factors, by additivity of individual degrees. The factors
would be homogeneous, by comparing least and greatest total degrees in
a domain. Every product of one monomial from each factor occurs without
cancellation because the variables are disjoint. Taking the first part
of a monomial of $F$ and the second part of the fresh monomial would
give a mixed monomial, a contradiction. This also proves irreducibility
after extension of the field. The enumeration of each term in
\eqref{sm:form} uses only a rule index and tape counters besides the
space of the rule generator. The output form $P_x$ therefore has the
specified uniformity.
\end{proof}

\section{Independent prime effects and long cyclic factors}\label{sec:smprime}

For a prime $p$ let $\mathbb F_p$ be the prime field, and put
\[
 \Delta_p(C)=\operatorname{rank}_{\mathbb Q} C-
                  \operatorname{rank}_{\mathbb F_p} C .
\]
Smith reduction shows that $\Delta_p(C)$ is exactly the number of
positive invariant factors divisible by $p$. More generally for
$G=\mathcal T(C)$ write
\[
 b_{p,h}(G)=\dim_{\mathbb F_p}(p^{h-1}G/p^hG),\qquad h\ge1 .
\]
On a cyclic summand of order $a$ this is one if $p^h\mid a$ and zero
otherwise. Thus $b_{p,1}$ is the field rank drop and the differences
$b_{p,h}-b_{p,h+1}$ count elementary divisors of order exactly $p^h$.
These numbers give a way to compare the stronger realization theorem
with statements about ranks alone.

\subsection{Specifying the rank loss at many primes}

\begin{corollary}\label{sm:primes}
For a polynomial list of distinct binary primes $p_i$ of polynomial bit
length, and nonnegative integers $w_i$ of polynomial bit length computed
in polynomial space, one form as in Theorem~\ref{sm:main} satisfies
\[
 \Delta_{p_i}(C_k)=w_i
\]
simultaneously. At every other prime the drop is zero. The same drops
hold for the sum of all derivative dimensions.
\end{corollary}
\begin{proof}
For any even positive integer $a$ use the matrix $(a)$. For odd $a$
choose $\delta\in\{-1,1\}$ so that $a\delta\equiv -1\pmod4$ and put
\[
 H_a=\begin{pmatrix}2&1\\1&2b\end{pmatrix},
 \qquad b=(1+\delta a)/4 .
\]
Its determinant is $\delta a$ and its entries generate the unit ideal.
In both cases the diagonal is even and the torsion is cyclic of order
$a$. Take $w_i$ copies of the block for $p_i$, padding to two coordinates
per block by zeros when needed. The indices of these blocks are
computable by accumulating the multiplicities in polynomial space.
One can add a dummy zero coordinate to allow the empty case. Apply
Theorem~\ref{sm:main}. The other derivative orders have no rank loss
since they are totally unimodular.
\end{proof}

Equivalently the drops are drops in length of the apolar algebra
defined separately over each field. Indeed in degree $j$ the quotient
by the differential annihilator is the image of the map sending a
differential operator to its value on the form. The squarefree
operators suffice, and this image has dimension $\operatorname{rank}C_j$.
Annihilators must be formed over the respective fields here. Reducing
a fixed integral quotient modulo $p$ need not commute with taking that
image.

As a decision application, for a fixed prime $p$ ask whether the middle
rank drops in characteristic $p$ relative to characteristic zero. This
problem for the displayed sparse forms is PSPACE-hard by setting the
multiplicity to the output of a polynomial-space decision. The two
implicit ranks can be compared in polynomial space by
Proposition~\ref{prop:th-upper}, giving completeness. A rank drop of
just one suffices in the affirmative case. For example taking $w_1,w_2$
to be the outputs of two unrelated decision procedures at $2$ and $3$
makes the two tests independent on one printed input.

\subsection{Long cyclic factors with small matrix entries}

The order of one generator of a finite abelian group can be much larger
than the maximum entry of a presentation matrix. We use this fact to
remove the polynomial bit bound on the \emph{orders} of primary summands.
A direct hyperbolic doubling of a nonsymmetric presentation would
duplicate its torsion. A border of at most two rows and columns will
instead give a single cyclic group.

\begin{lemma}\label{sm:border}
Let $p$ be prime and $N\ge1$. There exists an even-diagonal symmetric
integer matrix of size at most $N+2$, with entries of magnitude at most
$p+2$, having cyclic cokernel of order $p^N$. Its entries are accessible
in space polynomial in $\log(p+1)+\log(N+1)$.
\end{lemma}

\begin{proof}
When $p$ is odd let $r=\lfloor N/2\rfloor$ and choose the two by two
matrix $H=H_{p^{N-2r}}$ from the preceding proof. Thus the subscript is
either one or $p$. Set $f=(0,1)^{\mathsf T}$. When $p=2$ choose $e=1$
for odd $N$ and $e=2$ for even $N$, put $r=(N-e)/2$, and take $H=(2^e)$,
$f=(1)$. In each case
\[
 |\det H|=p^{N-2r}.
\]
For $r=0$ the required matrix is $H$ itself. Otherwise let $M$ be the
$r$ by $r$ upper bidiagonal matrix with $p$ on the diagonal and ones on
the superdiagonal. Let $u$ be the first standard vector of length $r$.
Use
\[
 Q=\begin{pmatrix}
 0&M&0\\
 M^{\mathsf T}&0&u f^{\mathsf T}\\
 0&f u^{\mathsf T}&H
 \end{pmatrix}.
\]
The leading $2r$ block is invertible over $\mathbb Q$, with inverse
having both diagonal blocks zero. Its Schur correction to $H$ is zero.
Consequently $|\det Q|=p^{2r}|\det H|=p^N$.

Reduce modulo $p$ and write a kernel vector as $(x,y,z)$. The first
equation gives $y=c u$. The first component of the second equation
forces $f^{\mathsf T}z=0$, since the first row of $M^{\mathsf T}$ is
zero modulo $p$. We also have $cf+Hz=0$. In the one-dimensional border
these equations give $z=0$ and $c=0$. For the two-dimensional border,
$z=(z_1,0)^{\mathsf T}$ and the first coordinate of the last equation
reads $2z_1=0$ in odd characteristic. Again $z=0$ and $c=0$. The only
remaining freedom is $x\in\ker M^{\mathsf T}$, of dimension one.
Thus precisely one invariant factor is divisible by $p$. The determinant
precludes any other prime, proving cyclicity. All entries are obtained
by arithmetic on the indices and the stated small numbers.
\end{proof}

\begin{theorem}[Prescribing a primary decomposition]\label{sm:large}
Suppose a list of pairs $(p_i,N_i)$ of primes and positive exponents
has at most singly exponential length, each entry of each pair has
polynomial bit length, and the length and indexed pairs are computable
in polynomial space. Repetitions are allowed. The form of
Theorem~\ref{sm:main} can be chosen so that
\[
 \mathcal T(C_k)=\bigoplus_i\mathbb Z/p_i^{N_i}\mathbb Z
 \qquad\text{up to isomorphism}.
\]
All other derivative matrices remain totally unimodular.
\end{theorem}
\begin{proof}
Use the direct sum of Lemma~\ref{sm:border} over the list. The sum of
the block sizes has polynomial bit length, even if both the number of
blocks and the size of a block are exponential. A scan with binary
counters locates the blocks of a row and column using polynomial space.
Different blocks give entry zero. Equal blocks use the access procedure
of the lemma. This verifies all hypotheses of Theorem~\ref{sm:main}.
\end{proof}

For instance, on input $1^s$ one can prescribe precisely one cyclic
factor of order $2^{2^s}$. Only one dimension is lost over the field of
two elements, just as for a single cyclic factor of order two. The
height of the filtration $2^hG$ distinguishes these cases. By choosing
$N=1+w$ one can put an entire polynomial-space output of polynomial bit
length in that height while the list of exceptional primes and the
field rank drops remain constant. No assertion that the individual
ranks are constant is needed.

For comparison, Newman \cite{NewmanTorsion} measures the vertex cost of
realizing a prescribed finite abelian group in the homology of a
simplicial complex of fixed dimension. Our size measure is the explicit
support description of a polynomial of growing degree. Its middle matrix
can be exponentially larger than that description. The distinction is
important for interpreting the large orders in Theorem~\ref{sm:large}.

\section{One coordinate power on an integral complete intersection}\label{sec:smci}

We turn the preceding matrices into multiplication maps without changing
their nonzero Smith factors. In particular the arithmetic variation will
occur inside a family whose underlying graded pieces are free abelian
groups of known ranks. Smith forms of multiplication by a linear form on
monomial complete intersections have been studied, for example, by
Chen, Guo, Jin and Liu \cite{CGJL} for trivariate rings. Here we allow
the number of variables to grow, fix all the square equations, and use
one extra monic equation containing the support data.

Let $P$ be any nonzero homogeneous multilinear sum of distinct monomials
of degree $D=2k>0$ in $n_0$ variables. Choose an integer $d>n_0$ and
put $n=d+D$. With $[n]=\{1,\ldots,n\}$ and $t_U=\prod_{i\in U}t_i$,
put
\begin{equation}\label{sm:algebra}
 B=\mathbb Z[t_1,\ldots,t_n]/(t_1^2,\ldots,t_n^2),\qquad
 L=\sum_{U\in\operatorname{supp}P}t_{[n]\setminus U},
 \qquad A=B[z]/(z^d-L).
\end{equation}
All generators have degree one. Padding $P$ to $n$ variables adds only
zero rows and columns to its derivative matrices. The support of $L$
is encoded by the same number of monomials as that of $P$.

\begin{theorem}\label{sm:ci}
The algebra $A$ is a finite free graded complete intersection over
$\mathbb Z$. Every geometric fibre is smoothable and has Hilbert series
\[
 (1+u)^n(1+u+\cdots+u^{d-1}).
\]
For $0\le j\le D$ the integer matrix of
\[
 m_j\colon A_j\longrightarrow A_{j+2d-1},\qquad a\longmapsto z^{2d-1}a
\]
agrees with $C_j(P)$ up to transposition, permutations and zero rows
and columns. For $j>D$ the target vanishes. The pieces for $j=k$
are complementary in socle degree $n+d-1$.
\end{theorem}

\begin{proof}
The successive square relations are monic in separate indeterminates
and the final relation is monic in $z$. A monic polynomial is a
nonzerodivisor in the polynomial ring in that variable over any
coefficient ring, by its leading term. The relations thus form a
regular sequence, and a basis is
\[
 t_I z^a,\qquad I\subseteq [n],\qquad 0\le a<d .
\]
Counting this basis gives the displayed series. In a field fibre a
vector killed by every $t_i$ has each coefficient in the $z$ basis a
multiple of $t_{[n]}$, by the squarefree basis of $B$. Multiplication
by $z$ kills such a vector exactly when only the term at exponent
$d-1$ remains, since $t_{[n]}L=0$. This proves the socle assertion
directly.

Every monomial in $L$ contains all the padding variables, at least one
of which exists. Hence $L^2=0$ and $z^{2d}=0$. Every input with positive
$z$ exponent is thus killed by $m_j$. On the remaining inputs we have
\[
 z^{2d-1}t_I
 =z^{d-1}Lt_I
 =z^{d-1}\!\!\sum_{\substack{U\in\operatorname{supp}P\\ I\subseteq U}}
                     t_{[n]\setminus(U\setminus I)} .
\]
Only output basis elements of $z$ exponent $d-1$ occur. Their $t$-degree
is $d+j$, so indexing them by complementary sets gives indices $J$
of size $D-j$. The coefficient is one exactly for disjoint $I,J$
with $I\cup J$ a support element of $P$. This proves the matrix
identity over the integers. The two degrees sum to the socle degree
when $2j=D$, and exceed the permitted target range when $j>D$ in
the stated sense that $j+2d-1>n+d-1$.

We give the smoothing separately from the graded calculation. Work over
any algebraically closed field $K$. Use parameters $s,a,b$ and replace
the defining equations by
\[
 t_i^2-st_i=0 \quad(1\le i\le n),\qquad
 z^d+az+b-L(t)=0 .
\]
The very same monic basis gives a finite free family over $K[s,a,b]$,
specializing at the origin to the required fibre. For a fixed nonzero
$s$, the $t$-equations give $2^n$ distinct points. Choose $a\ne0$.
The derivative $d z^{d-1}+a$ is a nonzero polynomial even if the
characteristic divides $d$. For each $t$-point its finitely many roots
exclude only finitely many values of $b$ at which the last equation
has a multiple root. Choose $b$ outside the finite union. There are then
$d$ distinct points over each $t$-point. More explicitly the product
of the monic discriminants over the substitutions $t_i\in\{0,s\}$,
multiplied by $s$, is nonzero at this choice and hence is a nonzero
polynomial in the parameters. On its nonvanishing open set all fibres
are reduced. A line from the chosen parameter to the origin gives a
one-parameter flat smoothing. The smoothings need not respect the
grading.
\end{proof}

\begin{corollary}\label{sm:ciprimary}
Every primary list of Theorem~\ref{sm:large} occurs as the torsion
of the cokernel of $m_k$ on a finite free complete intersection of
the form \eqref{sm:algebra}. All other maps $m_j$ have torsion-free
cokernels. For a polynomially bounded choice such as $d=n_0+1$ the
equation list has polynomial length and can be printed in logspace.
\end{corollary}
\begin{proof}
Apply the matrix identity to the polynomial produced by
Theorem~\ref{sm:large}. Each noncentral matrix has all nonzero
invariant factors equal to one. One can find $n_0$ and $D$ by
regenerating the polynomial, and each monomial complement by scanning
the variable indices and regenerating the corresponding term as needed.
All counters have logarithmic length.
\end{proof}

In particular the same Hilbert series can coexist with widely differing
arithmetic behaviour. For fixed $n,d$ the Hilbert series is independent
of the list of terms in $L$. For any finite collection of nonzero
inverse systems of a common degree one can use a common padded variable
count and a common $d$, so that this assertion compares the same
graded dimensions. In the prime-drop statement for one input it already
follows from the integral monic basis that these dimensions agree in
every characteristic. Any change arises in the map.

\subsection{A small multiplication matrix and its arithmetic}

For a visible example take $P=X_1X_2+X_1X_3+X_2X_3$, $d=4$ and $n=6$.
The corresponding last equation has right hand side
\[
 L=t_4t_5t_6(t_1+t_2+t_3).
\]
The domain of $m_1$ has basis $t_1,\ldots,t_6,z$. The last four
columns vanish. In the first three columns, order the active target
coordinates by the omitted element of $\{1,2,3\}$. The resulting
nonzero block is
\[
 \begin{pmatrix}
 0&1&1\\
 1&0&1\\
 1&1&0
 \end{pmatrix}.
\]
It has determinant two and a unit minor of size two. The torsion is
cyclic of order two. Both $m_0$ and $m_2$ have a unit entry and rank
one. The Hilbert series $(1+u)^6(1+u+u^2+u^3)$ is unchanged when the
rank of $m_1$ falls from three to two. The construction above permits
such a drop at many independently chosen primes, as well as arbitrary
allowed heights for the corresponding cyclic factors.

\section{One letter selects a list of integral catalecticants}\label{sec:switch}

The comparison in Theorem~\ref{thm:flag} used a change of one state
letter to redirect an exponentially long computation. We now use
one letter to select among explicitly supplied integer matrices.
We control exactly how many unit pivots are introduced, so that
differences of ranks will be meaningful even across characteristics.
The matrices in this section are given by their entries. The
succinct input convention of Theorem~\ref{sm:main} is no longer in
force. The degree and the dimensions must admit the addresses
specified below.

\subsection{Statement}

Fix a degree $D\ge4$ and a finite list of choices $t=1,\ldots,q$ with $q\ge2$. At each selected order $2\le k\le D/2$ prescribe a list of integer matrices $M_{k,t}$ of common shape $n_k\times m_k$ at that order. Assume positive dimensions and at least one selected order. Put $r=\sum_k n_k$ and let $K$ be the largest selected order.

Suppose a set $X$ of $D-1$ letters admits an intersecting antichain of $r$ distinct subsets, one of size $k$ per row at order $k$. This hypothesis holds whenever

\[
D\ge r+K.
\]

Indeed, use a common letter $c$, one separate marker per row, and the first $k-2$ letters from a shared list of $K-2$ fillers. Extra letters can remain unused in the addresses. At a single order, taking all $k$-subsets through $c$ allows up to $\binom{D-2}{k-1}$ rows.

\begin{theorem}\label{thm:switch} There are squarefree homogeneous polynomials over the integers

\[
F_t=G+z_t\prod_{x\in X}x
\]

with coefficients in $\{0,1\}$ on one fixed alphabet. The $z_t$ are distinct and outside $X$. They may occur in $G$. Every $F_t$ is concise and absolutely irreducible over every field. Write $C_j(F)$ for the coefficient matrix of the order-$j$ partial derivatives, with differentiation indices on the rows. For $0<j<D$ there are explicit integers $h_j$ independent of $t$ such that, up to integral invertible row and column operations and zero padding,

\[
 C_j(F_t)\ \sim_{\mathbb Z}\ I_{h_j}
 \ \oplus\ \bigoplus_{k=j} M_{k,t}
 \ \oplus\ \bigoplus_{D-k=j} M_{k,t}^{\mathsf T}.
\]

Both sums range over selected orders. In particular, at the middle of an even degree both blocks occur. The two end orders have rank one with a unit pivot. The alphabet, offsets and matrix dimensions can be fixed from the shapes, addresses, number of choices and entry bit bound alone. The identity block counts the \emph{added} units. The prescribed matrices can contribute further units.

This is equivalence of rectangular homomorphisms. No congruence of symmetric forms is asserted. A precise count of all extra pivots is given below.
\end{theorem}
We prove the theorem in five steps. A binary presentation first
confines the dependence on the choice to one entry per top row.
The intersecting addresses let one monomial realize all these
entries. The main issue is that every partition of that monomial
also contributes an entry somewhere. We will cover the unwanted
ones with private terms and then eliminate them over the integers.

\subsection{Encoding each list by binary matrices}

Work first at one order and suppress $k$. Write $n=n_k$, $m=m_k$. Choose $b\ge1$ with all absolute entries below $2^b$, and put $L=b+2$. Each entry is a sum of distinct powers $(-2)^a$ for $0\le a<L$. Indeed the attainable interval starts at zero for zero digits. Adding a digit joins two adjacent translates of the previous interval of length $2^a$. The two highest powers have opposite signs and magnitudes at least $2^b$.

Make a set of $s=qn+2Lm$ internal indices. First come sources $(i,t)$ for each row and choice. Next come two indices per column and level $a$, in descending level order. We specify a unit upper triangular binary matrix $B$ and a binary $s\times m$ matrix $V$. Except for the prescribed diagonal, all unspecified entries are zero.

\begin{enumerate}
\item At level zero in column $l$, both rows of $V$ are the unit vector $e_l$.
\item At any higher level put ones in each of the two rows of $B$ in both positions for the preceding level of the same column.
\item In source row $(i,t)$ put a one in $B$ at the first copy of level $a$ for column $l$ precisely for the digits used in $(M_t)_{il}$.
\end{enumerate}

Solving $BW=V$ from the bottom gives $(-2)^a e_l$ at each copy and $-(M_t)_{i,*}$ at source $(i,t)$. Let $U_t$ be the $n\times s$ matrix choosing source $(i,t)$ in row $i$. Then

\[
P_t=\begin{pmatrix}0&U_t\\ V&B\end{pmatrix}
\ \sim_{\mathbb Z}\ I_s\oplus M_t.
\]

Indeed on input $(x,y)$ substitute $(x,B^{-1}(y-Vx))$ and then subtract $U_tB^{-1}$ times the second output from the first. Both operations are integral automorphisms. The first output is $-U_tB^{-1}Vx=M_tx$. Only the top $n$ rows of $P_t$ change. Each such row has a single one.

\subsection{Realizing all changing rows by one term}

Use one address $A_i\subset X$ for each row, with row labels distinct across orders. Put

\[
R_{i,t}=\{z_t\}\cup (X\setminus A_i).
\]

A \emph{terminal} is a set of letters representing one row or column of a binary matrix. For the top rows use $A_i$, and for the source columns use $R_{i,t}$. For every other row or column allocate a separate fresh set, disjoint from every other fresh set and all old letters. At order $k$ row sets have size $k$ and column sets have size $D-k$. All terminals have size at least two. No terminal properly contains another. For old letters this uses the antichain, pairwise intersection, and the presence of the selector in each $R_{i,t}$.

The fixed ones in the bottom rows of $P_t$ give supports by taking the union of their row and column terminals. Include the corresponding monomials in $G$. Each such union has a fresh row and contains exactly its two terminals, since the only possible old letters form at most one terminal. The unions are distinct. For later use also record every \emph{potential} such union, including all source digit positions whether used or unused. For definiteness take exactly the fixed diagonal, level and level-zero positions of the binary presentation, together with all possible source digit positions. Use this same list when calculating the offsets. Do not add monomials for absent entries.

The only varying support is $X\cup\{z_t\}$. Consider a partition of it into two nonempty parts, each containing a terminal. Orient it with $z_t$ on the second side, so the first side $S\subseteq X$ contains some $A_i$. The second side cannot contain another address, since all addresses meet. It contains some $R_{l,t}$, whence $A_i\subseteq S\subseteq A_l$. Antichain forces $S=A_i=A_l$. Conversely every such split works. Thus these partitions realize exactly the top ones of every $P_t$ at once.

\subsection{Removing all other partitions}

Here is a finite family $\mathcal U$ of nonempty terminal-free sets of size less than $D$. The family is chosen once for the entire list. A set is terminal-free if it contains no terminal.

\begin{enumerate}
\item Include every singleton of the alphabet used so far, including every fresh row and column letter.
\item For each potential fixed union $E\cup H$ of two terminals, include $(E\setminus\{e\})\cup(H\setminus\{h\})$ for every $e\in E,h\in H$.
\item Include every maximal subset of $X$ containing no address. Also include every $R_{i,t}\setminus\{v\}$ for $v\in R_{i,t}$.
\end{enumerate}

Discard duplicates. In item 2 no third terminal is present in the union. In item 3 no other terminal lies inside $R_{i,t}$. These observations prove terminal-freeness. Every undesired partition of a fixed union has a side missing at least one letter from each terminal, since otherwise the two sides contain the two whole terminals. For a varying support, orient as above. If $S$ has no address use the first half of item 3. Otherwise $S$ strictly contains some $A_i$ unless the partition is desired, so its opposite side is a proper subset of $R_{i,t}$. Consequently every undesired partition has a nonempty side in the downward closure of $\mathcal U$, and neither side of a desired partition is in that closure.

For the marker and filler construction, item 3 needs only linearly many maximal subsets of $X$. Their complements are minimal hitting sets. A hitting set containing $c$ reduces to $\{c\}$. Without a filler it must contain all markers if $c$ is absent. With earliest filler $p_a$ it suffices to take $p_a$ and the markers of rows with $k-2<a$. This list covers every minimal hitting set. Thus the number of terms and letters is polynomial in $D$, the list dimensions, $q$ and $b$ for this choice of addresses.

For each $U\in\mathcal U$ add to $G$ one monomial on $U\cup Q_U$, where $Q_U$ has $D-|U|$ entirely new letters private to that term. Stop here. These terms are distinct and different from all previous terms. Call the letters outside the private sets basic letters.

\subsection{The exact count over the integers}

Squarefree differentiation gives coefficient one for a supported partition and zero otherwise. Repeated differentiation indices and nonsquarefree output monomials only add zeros. Thus we may work with subsets of sizes $j,D-j$. An entry is one exactly when the two subsets are disjoint and their union is a support.

Let $d_a$ count distinct $a$-subsets contained in at least one $U\in\mathcal U$. Set

\[
u_j=d_j+d_{D-j}+
 \sum_{U\in\mathcal U}\left[
 \binom Dj-\binom{|U|}j-\binom{|U|}{D-j}\right].
\]

Binomial coefficients outside their range vanish. Here and below the downward closure is counted without multiplicities.

If a private set is split between the two sides, each side identifies its unique support and hence its unique opposite side. These entries form an isolated partial permutation. For each private set the count is the bracketed expression, by excluding the two ways all private letters can lie on one side.

Every remaining nonzero entry from a private term joins a nonempty basic subset $S\subseteq U$ to its complement in $U\cup Q_U$. That complement contains the entire private set and occurs nowhere else in its row or column direction. Choose one such private partner for each distinct basic subset on each side. These give $d_j+d_{D-j}$ pivots. Extra partners have duplicate unit rows or columns and can be cleared by subtraction. In particular there is no double counting at the middle order, where a basic subset has separate row and column copies.

After permutations, the remaining map, omitting zeros, has the shape

\[
(x,y,z)\longmapsto (Ax+y+B'z,\ x,\ Cx+Tz).
\]

Here $x$ indexes the covered basic columns, $y$ the private partners of covered basic rows, and $z$ the uncovered basic columns. Substituting $y-B'z$ for $y$ and subtracting $A$ and $C$ times the second output from the first and third leaves $(y,x,Tz)$. These are integral shears. Only the uncovered basic entries survive in $T$.

By the preceding cut and covering arguments the nonzero part left is precisely the direct sum of the required binary matrices and their transposes, with zero rows and columns retained or padded as needed. At the middle order, order the columns oppositely to the rows to separate the two blocks. Applying the binary matrix calculation finishes the theorem with

\[
h_j=u_j+\sum_k \bigl([j=k]+[j=D-k]\bigr)(qn_k+2Lm_k).
\]

One common $L$ suffices. This formula is exact even when all prescribed entries vanish. It does not require finding Smith forms of the large derivative matrices.

\subsection{Conciseness and irreducibility}

At order one every basic letter has a private partner by item 1. Private letters from packs of size at least two contribute split pivots, one per letter. A private singleton is opposite a distinct basic set of size $D-1$, contributing one pivot. Hence all first derivatives are independent over every field.

In any factorization over an extension field, degrees in each variable add. Multiaffinity therefore forces the variable sets of the two factors to be disjoint. Products of their support monomials cannot cancel. A private letter occurs in just one term, forcing the factor without that letter to be a monomial. But two different singleton masks have disjoint supports, so no nonconstant monomial divides the form. This completes the proof of Theorem~\ref{thm:switch}.\hfill$\square$ This proves absolute irreducibility.

\subsection{What can be prescribed}

\emph{Torsion.} At each selected noncentral order and each choice prescribe any finite abelian group by using diagonal entries equal to its cyclic orders. Pad to common shape by ones. The torsion of the integral cokernel is exactly the prescribed group at that order and its complementary order. At the middle it is two copies. All unselected orders outside these pairs are torsion-free.

\emph{Characteristic profiles.} For each choice and selected order specify a generic rank $g$ and drops $0\le e_p\le g$ at finitely many primes. Use $g$ diagonal slots with entry $\prod_{p:e_p\ge l}p$ in slot $1\le l\le g$, then zeros to a common positive size. The rank of this block is $g$ in characteristic zero and $g-e_p$ in characteristic $p$. The apolar Hilbert value equals the rank of the derivative map by the first isomorphism theorem. The same holds for ordinary derivatives in small characteristic here because every support is squarefree.

In particular every eventually constant \emph{signed} difference profile between two choices is possible at each selected lower order, doubled in the middle, subject to the address sizes. For desired second-minus-first difference $\delta_p$ with $\delta_p=\delta_0$ for all but finitely many primes, where $\delta_0$ is the characteristic-zero difference, choose large nonnegative generic ranks with $g_2-g_1=\delta_0$. Take $e_{1,p}=\max(\delta_p-\delta_0,0)$ and $e_{2,p}=\max(\delta_0-\delta_p,0)$. Increase both generic ranks together until all drops fit. Complementary orders agree by transposition. Choose the degree and addresses to accommodate the resulting dimensions. This statement controls differences, not arbitrary absolute Hilbert functions.

\emph{Example.} Take $D=6$, $X=\{c,a,b,p,u\}$, addresses $\{c,a\}$ and $\{c,b,p\}$. Use scalar lists $(2,0,5)$ at order two and $(-3,1,0)$ at order three. From the first to the second choice the degree-two value decreases by one except in characteristic two. The middle value increases by two only in characteristic three. From the second to the third choice the degree-two value increases by one except in characteristic five, and the middle value decreases by two in all characteristics. In both comparisons a single letter is replaced in a single term.

\section{Jordan strings with prescribed starting degrees}\label{app:secj}

Suppose one is given a homogeneous Artinian complete intersection and a
linear form. Its Hilbert series tells us how many vectors will occur in a
homogeneous Jordan basis for multiplication by the form, degree by degree.
It leaves a matching problem. Which vectors in one degree continue a
string from a previous degree? Which start new strings? In the family
below there are just two possible lengths. Even if we forget all the
starting degrees, the number of strings of the larger length can carry
a polynomial-space output.

We use \emph{Jordan degree type} in the sense discussed in
\cite{AIMSurvey}. A string of length $b$ starting in degree $j$ for
multiplication by $\ell$ is a list
\[
 u,\ell u,\ldots,\ell^{b-1}u,\qquad
 u\text{ homogeneous of degree }j,\quad
 \ell^{b-1}u\ne0,\quad \ell^b u=0.
\]
In a decomposition into strings the combined lists are a basis.
The multiset of pairs $(j,b)$ is intrinsic. For $i\le t$, the rank of
multiplication by $\ell^{t-i}$ from degree $i$ to degree $t$ counts
strings containing both degrees. Subtract the corresponding rank from
degree $i-1$ to $t$ to count strings starting exactly at $i$ and reaching
$t$. Subtracting the analogous difference for $t+1$ gives the count
ending exactly at $t$. In these conventions every space outside the
grading is zero. The ordinary Jordan type forgets $j$.

The construction is a free extension, in the framework of
\cite{IMMFree}. The special role of positive characteristic can be seen
directly on a chart of linear forms. We give the calculation over a
general field first, separating the operator designated in the input
from an operator chosen at the geometric generic point.

\subsection{From a complementary monomial to a pair of strings}

Let $P=\sum_S c_S x_S$ be a nonzero homogeneous multilinear form of
degree $D\ge1$ in $n_0$ variables over a field $k$, where
$x_S=\prod_{i\in S}x_i$. Put $c_S=0$ for unlisted sets. Take $d>n_0$,
put $n=d+D$, and regard $P$ as a form in $n$ variables. Use the
complementary construction of Theorem~\ref{sm:ci} with the following choices of symbols.
\[
 B=k[t_1,\ldots,t_n]/(t_1^2,\ldots,t_n^2),\qquad
 L=\sum_S c_S t_{[n]\setminus S},\qquad A=B[z]/(z^d-L).
\]
All variables have degree one. Write $h_j$ for the dimension of the
space of derivatives of $P$ of order exactly $j$, setting $h_j=0$
outside $[0,D]$, and put $H=\sum_j h_j$. The unused variables leave
these dimensions unchanged. The algebra $A$ is free of rank $d$ over
$B$ and has fibre $k[z]/(z^d)$ on killing the positive part of $B$.

\begin{theorem}\label{app:jordan}
The smoothable graded local Gorenstein complete intersection $A$ has
Hilbert series and socle degree
\[
 (1+X)^n(1+X+\cdots+X^{d-1}),\qquad s=n+d-1.
\]
For multiplication by $z$, the complete list of string counts is
\[
\begin{array}{c|c|c}
 \text{length}&\text{starting in degree }j&\text{all starts}\\ \hline
 2d& h_j & H\\
 d& \binom nj-h_j-h_{j-d}& 2^n-2H .
\end{array}
\]
If the characteristic is $p>0$ and $d$ is a power of $p$, the same
table applies to every linear form with nonzero coefficient of $z$,
over every extension field. In particular it gives the geometric
generic Jordan degree type in this case.
\end{theorem}

\begin{proof}
The regular sequence and smoothability assertions follow from the
monic presentation and deformation in Theorem~\ref{sm:ci}. The free
basis $1,z,\ldots,z^{d-1}$ gives the Hilbert series. There is a useful
choice of socle functional
\[
 \lambda(a)=[z^{d-1}t_{[n]}]a,
\]
where brackets refer to expansion in the monic basis over the squarefree
basis of $B$. The product pairing for $\lambda$ pairs monomials with
their complements. In fact if the two $z$ exponents add to at least
$d$, reduction subtracts $d$ from their sum, leaving an exponent at
most $d-2$. This verifies perfection directly. The positive ideal is
nilpotent and the quotient is $k$, so $A$ is local.

First study multiplication by $L$ on $B$. Pair $B_{j+d}$ with
$B_{D-j}$ by extracting $t_{[n]}$. This pairing is perfect when
$0\le j\le D$. The resulting matrix on a $j$-subset $I$ and a
$(D-j)$-subset $J$ has entry
\[
 [t_{[n]}](Lt_I t_J)=
 \begin{cases}
 c_{I\cup J}&I\cap J=\varnothing,\\
 0&\text{otherwise}.
 \end{cases}
\]
The right side is the coefficient of $x_J$ in the derivative indexed by
$I$. Repeated differentiation in a variable gives zero, so this matrix
sees the whole derivative space even in positive characteristic.
Consequently $\operatorname{rank}(L:B_j\to B_{j+d})=h_j$ for all $j$,
the remaining cases being zero by degree.

Every term of $L$ has the same unused variable as a factor and hence
$L^2=0$. Choose a homogeneous basis of $LB$, and choose homogeneous
preimages $b_\nu$ of its elements. Complete the basis $Lb_\nu$ inside
$\ker L$ by homogeneous vectors $e_\mu$. Then the three lists
$b_\nu,Lb_\nu,e_\mu$ together form a basis of $B$, since the classes
of the first list are a basis modulo $\ker L$. In $A$ the relation
$z^d=L$ joins the two lists associated to $b_\nu$ into the string
\[
 b_\nu,zb_\nu,\ldots,z^{d-1}b_\nu,\quad
 Lb_\nu,zLb_\nu,\ldots,z^{d-1}Lb_\nu.
\]
The vector $e_\mu$ starts a string ending at $z^{d-1}e_\mu$. Freeness
over $B$ proves that these are all the strings. In degree $j$ of $B$,
there are $h_j$ preimages and $h_{j-d}$ image vectors, leaving exactly
the stated number of $e_\mu$.

Finally suppose $d=p^a$. Every $v\in B_1$ satisfies $v^d=0$ by
Frobenius since $d\ge2$. The graded substitution $z\mapsto z+v$ fixing
$B$ preserves the defining relation and has inverse $z\mapsto z-v$.
Thus multiplication by $z+v$ is conjugate to multiplication by $z$.
Scaling by a nonzero constant leaves lengths and starting degrees
unchanged. This argument is valid over the ground field on the whole
indicated chart and commutes with scalar extension.
\end{proof}

\begin{corollary}\label{app:jranks}
Let $\ell$ be as in Theorem~\ref{app:jordan}, either the coordinate $z$
or a linear form covered by the characteristic hypothesis. For every
integer $u\ge0$,
\[
 \operatorname{rank}(\ell^u:A\to A)
   =H(2d-u)_++(2^n-2H)(d-u)_+,
 \qquad a_+=\max(a,0).
\]
In particular the rank at $u=d$ is $dH$. For each $j$ one has
\[
 \operatorname{rank}\bigl(\ell^{2d-1}:A_j\longrightarrow
 A_{j+2d-1}\bigr)=h_j .
\]
\end{corollary}
\begin{proof}
A length-$b$ string contributes $(b-u)_+$ to the total rank. At
$u=2d-1$ exactly the first vector of each long string survives.
\end{proof}

This distinguishes two ways of reading the same degree-$D$ form.
A full power map reads a sum over orders. A graded component of the
last nonvanishing power reads a single order, without including any
contribution from an earlier start. As a check on the grading,
put $h(X)=\sum_j h_j X^j$. The two starting polynomials are $h(X)$
and $(1+X)^n-(1+X^d)h(X)$. Multiplication by the respective string
polynomials $(1-X^{2d})/(1-X)$ and $(1-X^d)/(1-X)$ and addition
eliminate $h(X)$ identically.

\subsection{Why the characteristic hypothesis changes the question}

There is a contrasting calculation for large characteristic. We give
details to isolate the logical role of the generic point in the
complexity statements. The argument is the monomial deformation method
for free extensions \cite{IMMFree}, here with an explicit sufficient
bound on the characteristic.

\begin{proposition}\label{app:large}
If $\operatorname{char} k=0$ or $\operatorname{char} k>s$, then for a
geometric generic linear form $\ell$ in $A$, every power map
$A_i\to A_{i+u}$ has maximal possible rank. In this range the generic
Jordan degree type depends only on $n,d$.
\end{proposition}

\begin{proof}
Consider first the monomial algebra $B[z]/(z^d)$. We prove that
multiplication $E$ by the sum of the variables decomposes it into
strings centered at $s/2$, meaning that the starting and ending degrees
sum to $s$. Start with the single string on $k[z]/(z^d)$ and introduce
one square-zero variable at a time. Suppose a current string is
$u_0,\ldots,u_{r-1}$ with $Eu_i=u_{i+1}$ and $u_r=0$, starting in
degree $j$. In the tensor product with $k[t]/t^2$, write $E'=E+t$
for the new operator and use the same symbols for the lifted vectors.
Then
\[
 (E')^i u_0=u_i+i t u_{i-1}\quad(1\le i\le r).
\]
This gives a string of length $r+1$ since $r$ is nonzero in $k$.
If $r\ge2$, the second string starts at $u_1-(r-1)t u_0$ and has
successive vectors
\[
 u_{i+1}+(i-r+1)t u_i,\qquad 0\le i\le r-2.
\]
Its next vector is zero. At each overlapping degree the difference of
the two coefficients of $t u_i$ is $r$, so the lists form a basis.
The two pairs of endpoint degrees sum to $2j+r$, one more than before.
The case $r=1$ requires only the first string. At every induction step
$r$ is at most the previous top degree plus one and hence at most $s$.
This proves the assertion about centers. All the resulting intervals
are nested, so the number containing both $i$ and $i+u$ is the smaller
of the two Hilbert values.

Replace $z^d=0$ by $z^d=\tau L$. In the monic basis the matrices of
all power maps for the same sum of variables depend polynomially on
$\tau$. The finitely many required nonzero minors at zero remain
nonzero on a common open set meeting $\tau\ne0$ over the algebraic
closure. Every such nonzero fibre is graded isomorphic to $A$ by a
rescaling of $z$ using a $d$-th root of $\tau$. Transporting the linear
form gives a witness in $A$. Nonvanishing of the power minors is open
in the coefficients of the linear form. The rank recovery formula at
the start of the section now gives the result.
\end{proof}

For example, take $P=x_1x_2+x_3x_4$, $d=5$, $n=7$. Its four first
derivatives are distinct coordinate variables and
$(h_0,h_1,h_2)=(1,4,1)$. In characteristic five the generic type has
six strings of length ten and $116$ of length five. Their combined
length is $640=5\cdot2^7$. In characteristic zero the same lengths
occur at the coordinate $z$, whereas a generic form has a string from
degree zero to degree eleven and thus of length twelve. A designated
coordinate can therefore retain information that disappears under a
generic choice.

\subsection{Complexity for compact presentations}

\begin{theorem}\label{app:jcost}
Present $A$ by its displayed equations, with unit coefficients on the
listed terms of $L$ and with all variables explicitly indexed. Measure
the size by the sparse input, including the list of square equations.
Over a fixed field the number of longest strings of multiplication by
$z$ is complete for polynomial-space functions of polynomial output
length under logspace metric reductions. Its second least significant
bit is PSPACE-complete under logspace many-one reductions. In fixed
characteristic $p>0$ these conclusions also hold for the geometric
generic type on the subfamily with $d$ a power of $p$.

For even $D$, comparing the number of longest strings starting at
$D/2$ with an input threshold is PSPACE-complete under polynomial-time
many-one reductions, even with a promise of equality or deficit two.
The corresponding count is complete under polynomial-time metric
reductions for the same function class.
\end{theorem}

\begin{proof}
Apply Theorem~\ref{thm:packing} to a $q$-bit output $w$. The total
dimension of the constructed polynomial is $2w$ modulo $2^{q+1}$.
Take $d=n_0+1$ in characteristic zero and the least power of the fixed
prime greater than $n_0$ otherwise. Then $d\le p n_0$ in the latter
case. All parameters and the monomial complements are produced by
logspace counters and rescanning the list. By Theorem~\ref{app:jordan}
the required multiplicity is exactly $H$, since $P\ne0$ implies
$H>0$. Bits $1$ through $q$, numbering from zero, recover the whole
output. Taking $q=1$ proves the bit lower bound. For the threshold
assertion use Theorem~\ref{thm:th-exact} instead. The multiplicity in
question is $K+2w$, with $K$ known in polynomial time. A decision bit
gives the comparison with $K+2$, and the general output is recovered
by subtracting $K$ and dividing by two.

For the upper bounds recover $P$ by taking complements. The matrices
for $h_j$ have entries in $\{0,1\}$ and polynomial-space access. Apply
Proposition~\ref{prop:th-upper} over the prime field, since extending
that field does not change the ranks. Summing over the orders needs a
polynomial-bit counter. In fact the entire table of binary
multiplicities can be returned in polynomial space. Listing one integer
per string would be a different output convention.
\end{proof}

\subsection{A contraction of a tensor with known border rank}

The above free extension supplies another way to separate the cost of
describing an object from the cost of measuring it. Use divided-power
coordinates dual to ordinary monomials, so action by $t_i$ or $z$
lowers an exponent by one without multiplying by the old exponent.
The functional $\lambda$ of Theorem~\ref{app:jordan}, evaluated on the
polynomial ring before taking the quotient, is represented by
\[
 \Phi=Z^{[d-1]}X_{[n]}+Z^{[2d-1]}P(X).
\]
Here $X_{[n]}=\prod_{i=1}^n X_i^{[1]}$. Indeed only $z$ exponents
$d-1$ and $2d-1$ can contribute, by $z^d=L$ and $L^2=0$.
At exponent $2d-1$ the functional takes $t_I$ to the coefficient of
$t_{[n]}$ in $Lt_I$, namely $c_I$. The annihilator of $\Phi$ is the
displayed defining ideal of $A$, because any nonzero class in $A$
pairs nontrivially with some other class.

\begin{proposition}
Let $N=d2^n$. The trilinear form
$\mathcal T(a,b,c)=\lambda(abc)$ on $A$ has ordinary border rank $N$
over an algebraic closure. Its symmetric border rank, defined using
weighted cubes of covectors in tensor coordinates, is also $N$.
For the forms $\ell$ in Theorem~\ref{app:jordan} the contraction
$\mathcal T(\ell^d,-,-)$ has matrix rank $dH$.
\end{proposition}
\begin{proof}
Contraction at the unit gives the perfect product pairing. A sum of
$r$ simple tensors contracts to a matrix of rank at most $r$, and this
rank condition is closed by minors. This gives the lower bound even
for ordinary border rank. For the upper bound vary the product law in
the smoothing, holding the coefficient functional fixed in the monic
basis. The structure constants vary regularly there. On a split fibre
the functional is a weighted sum of the $N$ coordinate characters.
The associated trilinear tensor is the sum of the corresponding
weighted cubes. Specialization gives the symmetric bound. Finally,
$\mathcal T(\ell^d,-,-)$ is multiplication by $\ell^d$ followed by
the perfect pairing, so Corollary~\ref{app:jranks} gives its rank.
\end{proof}

Thus one specified contraction of a tensor whose border rank is known
can be used to read $H$ by exact division. The input here consists of
the sparse algebra presentation and the coefficient rule for
$\lambda$. The expanded tensor has $N^3$ entries. In small
characteristics evaluating a symmetric tensor on the diagonal can lose
coordinates, which is why the proposition uses tensors throughout.

\section{Dimensions of derivations, differentials and automorphisms}
\label{app:seca}

The preceding section changes a form into a larger algebra whose
multiplication contains the derivative matrices. Here we return to
the apolar algebra itself. Its space of derivations is defined without
specifying an element of the algebra. To read a computation in its
dimension, we first express that dimension using derivatives and a
single raising operation. Then we construct a second algebra that
allows the length of the original algebra to be read from the dimension
of derivations of a new one. The second step is important because a
difference of two large ranks need not preserve the information in
either rank alone.

Let $F$ be a nonzero homogeneous multilinear polynomial of positive
degree in $n$ variables over $k$, and put
\[
 R=k[t_1,\ldots,t_n],\qquad I=\operatorname{Ann}_R(F),\qquad
 A_F=R/I,
\]
where $t_i$ acts by partial differentiation. For an algebra $A$ of this
form put $a(A)=\dim_k A$ and $\delta(A)=\dim_k\operatorname{Der}_k(A)$.
We consider all $k$-derivations, allowing changes of degree.

\begin{theorem}\label{app:dmain}
On sparse lists of monomials with unit nonzero coefficients over any
fixed field, computing either
\[
 \dim_k\operatorname{Der}_k(A_F),\qquad
 \dim_k\Omega_{A_F/k}
\]
is complete for polynomial-space functions of polynomial output length
under polynomial-time metric reductions. The second least significant
bit of either dimension is PSPACE-complete under deterministic logspace
many-one reductions. The hard inputs can be chosen absolutely
irreducible. The bit reduction uses the same list in all characteristics.

In characteristic zero the same conclusions hold for the dimension of
the algebraic group of algebra automorphisms after extension to an
algebraic closure.
\end{theorem}

The symbol $\Omega$ denotes K\"ahler differentials. We prove the theorem
in stages. An example at the end of the first stage explains the
restriction on the automorphism group statement.

\subsection{A rank identity for the upper bound}

We give the conormal calculation explicitly, including the change in
the raising operation in characteristic two. A related use of
derivatives and their first multiples for Fermat tails over the complex
numbers appears in \cite{TailTest}.

Pair $R$ with the graded dual whose basis elements $X^{[\alpha]}$
extract the coefficient of $t^\alpha$. The transpose of multiplication
by $t_i$ is contraction lowering the $i$-th index. Identify $F$ with
its squarefree dual vector, and write $\mathcal H$ for its span under
all contractions, including order zero. This coincides with the
ordinary derivative span since $F$ is multilinear. The product pairing
\[
 (u,v)\longmapsto ((uv)(\partial)F)(0)
\]
on $A=A_F$ is perfect. Indeed, if $u(\partial)F$ is nonzero, some
squarefree coefficient is nonzero and can be detected by another
contraction at zero. Thus $\mathcal H=I^\perp$ by the pairing and
$\dim\mathcal H=a(A)$. In particular the positive ideal is the unique
maximal ideal and the socle is the one-dimensional highest degree.
The pairing between complementary degrees is perfect.

The transpose of formal differentiation in $R$ is
\[
 R_i X^{[\alpha]}=(\alpha_i+1)X^{[\alpha+e_i]} .
\]
Use the enlarged space
\[
 \mathcal T_F=\mathcal H+\sum_{i=1}^n R_i\mathcal H .
\]
Here the subscript distinguishes this space from the earlier
trilinear tensor.

\begin{lemma}\label{app:diff}
Over any field,
\[
 \delta(A)=\dim_k\Omega_{A/k}=(n+1)a(A)-\dim_k\mathcal T_F .
\]
\end{lemma}
\begin{proof}
A derivation from $R$ to an $A$-module $M$ is determined by arbitrary
values on the variables. It factors through $A$ precisely when these
values satisfy the relations obtained by formally differentiating
elements of $I$. Thus $\Omega_{A/k}$ is the cokernel of the map
\[
 \nabla:I\longrightarrow A^n,\qquad
 g\longmapsto (\partial g/\partial t_i\bmod I)_i.
\]
The displayed image is already an $A$-submodule by the product rule.
A polynomial belongs to the kernel precisely if it annihilates
$\mathcal H$ and its first derivatives annihilate $\mathcal H$. Hence
the kernel, as a subspace of $R$, is $\mathcal T_F^\perp$. The
codimension of $I$ is $a(A)$, so the image dimension is
$\dim\mathcal T_F-a(A)$. This subtraction is finite dimensional after
discarding degrees above $\deg F+1$, since these all lie in the kernel.

Finally the perfect pairing identifies $A$ with
$\operatorname{Hom}_k(A,k)$ as an $A$-module. For any finite
$A$-module $M$ one has
\[
 \operatorname{Hom}_A(M,\operatorname{Hom}_k(A,k))
   \simeq\operatorname{Hom}_k(M,k).
\]
Evaluate at the unit in one direction, and send a functional $\psi$
to $m\mapsto(a\mapsto\psi(am))$ in the other. Taking $M=\Omega_{A/k}$
gives the asserted dimension of derivations.
\end{proof}

For the input model of Theorem~\ref{app:dmain}, a matrix spanning
$\mathcal T_F$ has rows indexed by subsets $J$ of variables and a
choice $i\in\{0,\ldots,n\}$, where zero omits the raising operation.
The unraised row has an entry one at a squarefree $X_S$ precisely
when $J$ misses $S$ and $J\cup S$ is a listed monomial. A raised entry
is obtained by undoing the specified raising step on a column and
multiplying by the original column's $i$-th exponent. Thus columns
can be indexed by words in $\{0,1,2\}^n$, and entries before field
reduction lie in $\{0,1,2\}$. Keeping the unraised rows alone computes
$a(A)$. Proposition~\ref{prop:th-upper} gives both ranks in polynomial
space. This argument uses no search for an ideal generating set.

An algebra automorphism is an invertible linear operator preserving
the unit and multiplication. These equations define an affine group
scheme of finite type, using the inverse determinant as an extra
coordinate. An infinitesimal point at the identity has the form
$1+\epsilon D$ with $\epsilon^2=0$. The product equations are
equivalent to the derivation rule and $D(1)=0$ follows from that
rule. The tangent dimension is therefore $\delta(A)$, unchanged by
scalar extension since the equations are linear. In characteristic
zero Cartier's theorem \cite{StacksCartier} gives smoothness. Translation
then identifies the group dimension with this tangent dimension.

For $F=x_1$ in characteristic two the algebra is $k[t]/(t^2)$.
Sending $t$ to $a+bt$ over a test algebra requires $a^2=0$ and $b$
invertible. The underlying reduced group has dimension one but both
parameters vary infinitesimally at the identity. This explains why the
theorem in positive characteristic concerns the tangent space.

\subsection{Two composition formulas}

The following bookkeeping will control both the lengths and the
dimensions of the infinitesimal symmetry spaces. For a graded local
algebra $A$ as above with maximal ideal $\mathfrak m_A$, set
\[
 e(A)=\dim_k \mathfrak m_A/\mathfrak m_A^2=\dim_k A_1.
\]
Write $c(A)$ for the rank of the constant-part map
\[
 \operatorname{Der}_k(A)\longrightarrow
 (\mathfrak m_A/\mathfrak m_A^2)^*,\qquad
 D\longmapsto (x\mapsto D(x)\bmod\mathfrak m_A).
\]
The map is well defined by the product rule. Its kernel has dimension
$\delta_0(A)=\delta(A)-c(A)$ and consists of the derivations preserving
the maximal ideal. Such derivations preserve the socle as well. Indeed
if $\mathfrak m_A y=0$, differentiating $xy=0$ for $x\in\mathfrak m_A$
gives $xD(y)=0$.

\begin{lemma}\label{app:prod}
For forms on disjoint variables with apolar algebras $A,B$, their
product has apolar algebra $A\otimes_k B$. For this tensor product
\[
\begin{aligned}
 a(A\otimes B)&=a(A)a(B),&
 e(A\otimes B)&=e(A)+e(B),\\
 \delta(A\otimes B)&=a(B)\delta(A)+a(A)\delta(B),&
 c(A\otimes B)&=c(A)+c(B).
\end{aligned}
\]
\end{lemma}
\begin{proof}
The two annihilator ideals kill the product, and the induced product
pairing is the tensor product of two perfect pairings. This proves the
algebra identification. The first line follows by the tensor grading.
A derivation restricts on $A$ to an $A\otimes B$-valued derivation of
$A$. Taking components in a basis of $B$ identifies the possible
restrictions with $\operatorname{Der}_k(A)\otimes B$. The analogous
description holds for the restriction to $B$. Every pair of such maps
extends uniquely by the product rule on simple tensors. For the
constant parts, applying the residue map to the other factor gives
precisely the original space of constants on each cotangent summand.
\end{proof}

Let $U_b$ denote the apolar algebra of a squarefree monomial of degree
$b$ on its own variables. It has length $2^b$, embedding dimension
$b$, and equations $t_i^2=0$. Direct differentiation gives
\[
 (\delta(U_b),c(U_b))=
 \begin{cases}
 (b2^b,b)&\operatorname{char}k=2,\\
 (b2^{b-1},0)&\operatorname{char}k\ne2 .
 \end{cases}
\]
In the second case $D(t_i)$ must belong to the annihilator of $t_i$,
the ideal $t_i U_b$ of dimension $2^{b-1}$. In the first case the
equations on $D$ vanish.

For sums of two forms we use the connected sum of Gorenstein algebras
\cite{AAMConnected}. For forms of the same degree $s\ge3$ on disjoint
variables its vector space has a shared unit and a shared socle, with
the interior degrees the direct sums of the two interior degrees.
Mixed positive products vanish. To see this description for apolar
algebras, normalize each top operator to give the value one on its
own form. Both then act by the same constant on the sum, and
interior derivatives from the two summands have positive degree
and disjoint monomial supports. Mixed operators vanish. These facts give the claimed vector
space and multiplication. Write $C=A\mathbin{\#}B$ for the result.
In particular
\[
 a(C)=a(A)+a(B)-2,\qquad e(C)=e(A)+e(B).
\]

\begin{lemma}\label{app:conn}
One has $c(C)=0$. Suppose some maximal-ideal-preserving derivation
on at least one factor acts as the identity on its socle. Then
\[
 \delta(C)=\delta_0(A)+\delta_0(B)+e(A)e(B)-1.
\]
\end{lemma}

\begin{proof}
For $x\in A_1$ and $y\in B_1$, take the degree-one part of
$D(x)y+xD(y)=0$. It is a sum of a multiple of $y$ and a multiple of
$x$. The two summands lie in complementary spaces, forcing both
constant-part maps to vanish. Since degree one generates, $D$ preserves
the maximal ideal and hence the socle.

Consider any positive $x$ from $A$ and the part of $D(x)$ in the
interior degrees of $B$. Multiplication by $B_1$ sends this part
into the socle. Indeed $D(x)y=-xD(y)$ belongs to the intersection
of the two positive summands, which is their common socle.
The components in degrees below $s-1$ must therefore be killed by
$B_1$ and hence by the positive ideal of $B$. They are zero. This
leaves a cross component in $B_{s-1}$ only. The cross component
vanishes on products of positive elements from $A$ by the product rule,
so it is given by a map $f:A_1\to B_{s-1}$. The other cross component
is a map $g:B_1\to A_{s-1}$.

On retaining the shared socle the two internal restrictions are
derivations on their respective factors. Indeed when differentiating
a positive product in a factor the cross components vanish after
multiplication. The restrictions must agree on the socle. This gives
one independent linear equation by the hypothesis on the socle
action. Finally $f(x)y+xg(y)=0$ says that $g$ is the negative transpose
of $f$ under the perfect pairings of degree one and degree $s-1$.
Thus $f$ is free and contributes $e(A)e(B)$ parameters. Conversely,
these data define a derivation. The equation checks mixed products
in degrees one and one, and for higher mixed degrees both terms are
zero by degree or by vanishing of the cross components on products.
This proves the formula.
\end{proof}

The socle hypothesis can be certified without computing derivations.
If a subset of variables meets every support of a form in exactly one
variable, give these variables weight one and the others weight zero.
The form is homogeneous for this second grading. The annihilator is
also homogeneous, as is seen by separating the weights of contraction
outputs. Multiplication by the weight on each homogeneous piece defines
a derivation and the top piece has weight one. This works even when
the ordinary degree is zero in the field. Disjoint sums carrying such
subsets again have one, by taking their union.

\subsection{An auxiliary algebra with odd derivation dimension}

In Lemma~\ref{app:prod} the unknown length and the unknown derivation
dimension both enter. To retain the length modulo a large power of two
we want the auxiliary length divisible by that power and the auxiliary
derivation dimension odd. The following construction arranges these
conditions using only polynomially many monomials. All parity statements
in the proof are about integer dimensions, regardless of the base field.

\begin{lemma}\label{app:aux}
Fix a bit length $q\ge1$. Let $h$ be the smallest positive even integer
such that $2^h>q+12$, and $L$ the least integer at least
$\max(q+1,h+4)$ with $L-h\equiv4\pmod 8$. For every even $D>L+4$
there is a homogeneous squarefree unit-coefficient list $G$ of degree
$D$ whose apolar algebra $B$ satisfies
\[
 2^{L+1}\mid a(B),\qquad \delta(B)\equiv1\pmod 2,\qquad c(B)=0.
\]
The list can be printed in logarithmic space in $q+D$ from unary
parameters. The three invariants and $e(B)$ are computable in
polynomial time in $q+D$ for any fixed characteristic.
\end{lemma}
\begin{proof}
Use $K=2^h+1$ disjoint summands. For each $r=h,\ldots,L-1$ use once
a form
\[
 M_r\bigl(M_{D-r}'+M_{D-r}''\bigr),
\]
where each $M_b$ is a squarefree monomial of degree $b$ and the three
monomials have pairwise disjoint supports. Fill the remaining slots
with single squarefree monomials of degree $D$. Here $L-h\le q+12$
by the choice of the residue class, and $2^h\le4(q+12)$ by minimality.
Thus the slots suffice and the list has polynomial size. Block numbers
and positions within the variable lists require only logarithmic space.

A special summand has algebra
$U_r\otimes(U_{D-r}\mathbin{\#}U_{D-r})$, since the supports of its
three factors are disjoint. Its length is
$2^r(2^{D-r+1}-2)=2^{D+1}-2^{r+1}$.
Each ordinary summand has length $2^D$. The shared unit and socle
therefore give
\[
 a(B)\equiv-2\left(\sum_{r=h}^{L-1}2^r+K-1\right)
           =-2^{L+1}\pmod{2^{L+1}}.
\]
Every factor used in a connected sum has socle degree at least three.
Each special summand admits a weight-one subset by taking one variable
from $M_r$, and any single variable works for an ordinary monomial.
Thus Lemma~\ref{app:conn} applies throughout, also to intermediate
connected sums.

Write $B_i$ for the summand algebras and $e_i=e(B_i)$. Each
$\delta(B_i)$ is even. For a special summand this follows because both
tensor factors have even length, and for an ordinary summand it follows
from the monomial formula. In characteristic two $c(B_i)$ equals $r$
for the special summand with index $r$ and $D$ otherwise, by the two
composition formulas. In other characteristics it is zero.
Meanwhile $e_i=2D-r$ for the special summand and $D$ otherwise. Since
$h$ is even, the number of odd $e_i$ is
$(L-h)/2\equiv2\pmod4$. Thus $\sum_i c(B_i)$ is even in every case,
and
\[
 \sum_{i<j} e_i e_j\equiv
 \binom{(L-h)/2}{2}\equiv1\pmod 2.
\]
After the first connected sum the constant part is zero. Iteration
now gives
\[
 \delta(B)=\sum_i\delta_0(B_i)+\sum_{i<j}e_i e_j-(K-1).
\]
This is odd since $K-1$ is even. The same formulas without taking
residues compute all required integers using polynomially many
operations on integers of polynomial bit length.
\end{proof}

For instance at $q=1$ one has $h=4$, $L=8$, $K=17$. The four special
summands use $r=4,5,6,7$. Exactly two embedding dimensions are odd.
Their one cross contribution makes the final derivation dimension odd.
Keeping the constant-component correction in characteristic two is
essential to the general argument.

\subsection{Reading a polynomial-space output}

\begin{proof}[Proof of Theorem~\ref{app:dmain}]
The upper bounds were proved using Lemma~\ref{app:diff}. For hardness
let $w$ be a nonnegative $q$-bit output of a polynomial-space
computation. Take the packed polynomial $P$ of Theorem~\ref{thm:packing}
of even degree $N\ge4$, so
\[
 a(A_P)\equiv 2w\pmod{2^{q+1}}.
\]
The packed disjoint sum has at least two positive-degree blocks.
The constant-component argument of Lemma~\ref{app:conn} therefore
gives $c(A_P)=0$ without a hypothesis about a socle action on $A_P$.

Choose $D$ to be the smallest even integer above $L+4$ such that
$s=N+D$ is divisible by four. Form the list $G$ of
Lemma~\ref{app:aux} using this degree, and put
\[
 F=PG+M_s
\]
on disjoint variable sets for $P,G,M_s$, with $M_s$ a fresh squarefree
monomial of degree $s$. This still has a polynomial-size list, since
the product has exactly the product of the two list lengths many
monomials. The supports ensure multilinearity and unit coefficients.

The form $F$ is absolutely irreducible. Over any extension field a
factorization into nonconstant factors would partition the active
variables between them by additivity of individual degrees. Each
factor would be homogeneous by considering the least and greatest
total degrees. Every monomial of the product would have a unique
expression as a product of factor monomials, so no cancellation is
possible. Take a monomial of $PG$ and the monomial $M_s$ and exchange
their contributions from one factor. Both factors have positive
degree, so a resulting mixed monomial must occur, a contradiction.

For $E=A_P\otimes B$, Lemmas~\ref{app:prod} and \ref{app:aux} give
$c(E)=0$. The last monomial supplies a socle action of weight one.
Consequently
\[
 \delta(A_F)=a(B)\delta(A_P)+a(A_P)\delta(B)
             +\delta_0(U_s)+s e(E)-1 .
\]
The first term is divisible by $2^{q+1}$ and $\delta(B)$ is odd.
It remains to explain how the correction $e(E)$ can be computed
without knowing the output. This dimension is the rank of the
first derivatives of $PG$, since the annihilator in degree one is
exactly their relation space. There are only as many derivatives as
variables, and the union of their monomial supports has size at most
the number of terms times the degree. Ordinary elimination over the
prime field suffices, with polynomial bit cost over the rationals
by the minor bound. Thus from one value of $\delta(A_F)$ compute
\[
 \left(\delta(A_F)+1-\delta_0(U_s)-s e(E)\right)
                 \delta(B)^{-1}\pmod{2^{q+1}} .
\]
The least nonnegative representative is $2w$, giving a polynomial-time
metric reduction.

For the bit assertion take $q=1$ and use the complement of the decision
bit for $w$. Now $s e(E)$ vanishes modulo four, as does
$\delta_0(U_s)$ by the monomial formula and $4\mid s$. Since
$\delta(B)$ is odd, one obtains
\[
 \delta(A_F)\equiv 2w-1\pmod4.
\]
For $w=0$ the second bit is one and for $w=1$ it is zero. The list
can be assembled in logspace using repeated scans of the packed list
and counters for blocks and monomials. No computation of $e(E)$ is
needed for this reduction. The same congruence holds for every field.
Lemma~\ref{app:diff} and Cartier's theorem in characteristic zero give
the other assertions.
\end{proof}

\subsection{All derivative orders with a single shift}

One more quantity admits a recovery from the same inputs. In
characteristic other than two let $V_F$ denote the linear span of
all derivatives, including $F$ itself, and their products by one
variable. In characteristic two project this span to squarefree
monomials, discarding every monomial divisible by a variable square,
and call the image $V_F$. These definitions include derivatives of
all orders together.

\begin{corollary}
For the respective measures just specified, computing $\dim V_F$ is
complete for polynomial-space functions of polynomial output length
under polynomial-time metric reductions, and the second least
significant bit is PSPACE-complete under logspace many-one reductions.
The same input restrictions as in Theorem~\ref{app:dmain} apply.
\end{corollary}
\begin{proof}
The unraised columns in Lemma~\ref{app:diff} use only squarefree
coordinates. In the enlarged matrix a single exponent can reach two.
If two is invertible, rescale the corresponding output basis vectors
by $1/2$. This identifies raising with ordinary multiplication by a
variable on the squarefree domain. If two is zero, exactly the
nonsquarefree contributions disappear. Thus
$\dim V_F=\dim\mathcal T_F$, giving membership in polynomial space.

With the preceding construction,
\[
 a(A_F)=a(A_P)a(B)+2^s-2\equiv-2\pmod{2^{q+1}} .
\]
Hence the number of variables $n$ and one measurement of $\dim V_F$
determine $\delta(A_F)$ modulo $2^{q+1}$ by
\[
 \dim V_F\equiv-2(n+1)-\delta(A_F)\pmod{2^{q+1}}.
\]
That residue suffices for the metric reduction.

For the bit reduction ensure $n$ is even. Count active variables
by rescanning the support list, and if necessary replace one variable
$y$ in $M_s$ by $y+y'$ for a fresh variable $y'$. The two corresponding
partial operators act identically on this new polynomial, and either
one acts as the former operator under substitution. Since substitution
is injective, the apolar algebra is unchanged. The resulting polynomial
remains absolutely irreducible by the same disjoint-support argument
and has unit coefficients. Now the congruence becomes
$\dim V_F\equiv-1-2w\pmod4$, with the same second bit as before.
\end{proof}

The distinction between the two conventions in this last result
cannot be removed by the column scaling argument in characteristic
two. Likewise, the derivation calculation concerns the apolar algebra
of the sparse inverse system. Smoothability in
Theorem~\ref{app:jordan} was proved for a larger complete intersection.
No smoothability hypothesis on an arbitrary $A_F$ is used in the
derivation reduction.

\section{Consequences and limits}

\subsection{Many thresholds for one Jordan degree type}

The interval construction has a consequence for a single operator.
Choose the form of Theorem~\ref{thm:band} for a list of
polynomial-space predicates, using one output bit per predicate.
In the notation of Theorem~\ref{app:jordan}, take $d$ greater than
the number of letters and use the complementary form in the last
equation of the complete intersection. The number of length-$2d$
strings beginning at degree $M-j$ is exactly $4A_j+2w_j$.
Consequently the decisions at all these starting degrees are
independent in the sense of a simultaneous logspace reduction.
In fixed positive characteristic take the least power of $p$
strictly greater than the number of letters. It is at most $p$
times that number. The assertions then hold for the geometric
generic Jordan degree type as well.

One can check the cancellation underlying this consequence without
computing any ranks. A change of two long strings at degree $i$
is exactly balanced by opposite changes of two short strings at
$i$ and two at $i+d$. In the Hilbert series this is the identity
\[
 2X^i(1+\cdots+X^{2d-1})
 =2(X^i+X^{i+d})(1+\cdots+X^{d-1}).
\]
Thus the complete intersection keeps a fixed Hilbert series while
its strings carry the outputs. The change is visible in the
grading of the strings even when the individual graded dimensions
cannot reveal it.

\subsection{A family of tests for prime dependence}

Fix any polynomial list of distinct primes and a polynomial list
of quantified Boolean formulas indexed by those primes.
Corollary~\ref{sm:primes} gives one sparse form for which the rank
in characteristic $p_i$ is smaller than in characteristic zero
precisely when formula $i$ is true. The drop, when present, is one.
No other order or other prime changes rank. This example helps
distinguish the two roles of the coefficient ring. In the
totally unimodular construction, selecting a field cannot conceal
or reveal an answer. In the integral construction the choice of
field can itself select the question being answered.

The upper bound for any one comparison uses two implicit ranks.
It does not require factoring a large invariant factor. Conversely,
even knowing the answer to every rank comparison does not in general
determine the exponent of a primary cyclic factor. Increasing the
order of a single cyclic summand from $p$ to $p^N$ leaves the
number of summands detected by reduction modulo $p$ unchanged.

\subsection{Questions}

The reductions leave several quantitative questions. How small a
degree suffices as a function of the size of the support for the
one-bit test? A fixed degree gives an explicit polynomial-size
matrix. The proofs here use a growing number of tape positions,
with two literal letters per position. A different encoding could
alter this dependence.

How much control of the unit factors can be retained when the
integer matrix is given by polynomial-space access? The explicit
selection theorem counts its extra pivots, whereas the implicit
construction discards units and zeros. Controlling them
simultaneously would relate absolute thresholds to the torsion
prescription in the same instance.

Finally, the hard generic Jordan examples use a power chosen for
the characteristic. The large-characteristic calculation in
Proposition~\ref{app:large} explains why the same family does not
answer the corresponding question in characteristic zero. The
generic problem for other families, with a specified sparse
presentation and known Hilbert series, remains a separate target.

\paragraph{Acknowledgments and disclosure.}
The machine encoding of Kolin Huang \cite{Huang} and the motivating
question of Garc\'ia-Marco, Koiran, Pecatte and Thomass\'e
\cite{GKM} are central to this work. AI systems assisted with
the mathematical arguments, literature review, drafting and checks.
The proofs here are mathematical arguments in prose. No formal
verification of the complete results is claimed.

\end{document}